\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
  \ifdefined\pdftrailerid\pdftrailerid{}\fi
\fi
\usepackage[margin=26mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,tabularx}
\ifPDFTeX\else
  \usepackage{unicode-math}
\fi
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Direct Algebraic Quadratic-Ciphertext Verifiable and Threshold Verifiable Encryption with Coherent Quantum qCCA2 Security from Plain LWE},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Bounded-norm linear short-vector algebraic relations with classical challenges and disclosures},
  pdfkeywords={verifiable encryption, threshold verifiable encryption, VE-qCCA2, TVE-qCCA2, plain LWE},
  bookmarksnumbered=true,
  pdflinkmargin=0.25pt
}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\eprint}[1]{\mbox{\href{https://eprint.iacr.org/#1}{ePrint~#1}}}

\title{Direct Algebraic Quadratic-Ciphertext Verifiable and Threshold Verifiable Encryption with Coherent Quantum qCCA2 Security from Plain LWE}
\newcommand{\subtitle}{Bounded-norm linear short-vector algebraic relations}
\author{Qian Peng\thanks{Sole corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-02}
\makeatletter
\ifXeTeX
  \newsavebox{\LinkLabel}
  \def\LinkDictionary bann#1\@nil{\def\LinkAction{#1}}
  \def\Hy@BeginAnnot#1{%
    \begingroup
    \def\@pdfm@mark##1{\LinkDictionary##1\@nil}%
    #1\setbox\LinkLabel=\hbox\bgroup}
  \def\Hy@EndAnnot{%
    \egroup
    \dimen@=\ht\LinkLabel
    \ifdim\dimen@<.81em \dimen@=.81em\fi
    \dimen@ii=\dp\LinkLabel
    \ifdim\dimen@ii<.2em \dimen@ii=.2em\fi
    \kern-.25pt
    \kern.25pt
    \box\LinkLabel
    \Hy@endcolorlink\endgroup}
  \renewcommand{\@cite}[2]{[\kern.045em#1\if@tempswa , #2\fi\kern.045em]}
\fi
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vspace{.65em}
    {\large\itshape\subtitle\par}
    \vspace{1.1em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{.55em}
    \@date
  \end{center}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
In verifiable encryption the very columns that encrypt the shares can serve
as inputs to a public algebraic check. This saves a second encoding, but a
privacy proof must then account for coherent queries to those same columns,
even when a server returns a randomized proof. We give reusable single-receiver
and threshold constructions for bounded-norm linear short-vector relations,
not general NP. Under honest initialization with erasures, public acceptance
unconditionally guarantees exact extraction of an integer solution within the
Euclidean or maximum norm bound. Every verified quorum recovers it in one round.
For linear instance and witness dimensions, at most quadratic public context,
fixed or polylogarithmic committees and a logarithmic width parameter,
ciphertexts and shares occupy $\widetilde O(n^2)$ bits and receiver public keys
$\widetilde O(n^3)$ bits.

We prove VE-qCCA2 and TVE-qCCA2 for coherent decryption, row recovery and
randomized share queries with classical challenges and disclosures. Statistical
witness indistinguishability under switched keys lets us change the proofs;
interference lets us compare the resulting oracles in one forward execution.
Under quantum hardness of polynomial-modulus plain decision-LWE with bounded
centered-binomial errors, the privacy loss is $K=16$. Fresh classical extraction
after simulated challenges has a separate loss of $K=4$. Neither final bound
has an additive error. The check requires no external general-purpose NP-NIZK,
global common reference string or classical or quantum random oracle.
\end{abstract}

\section{Introduction and guarantees}\label{sec:1}
The verifier checks linear combinations of the very columns from which the
servers read their shares. Reusing these columns keeps the ciphertext quadratic
up to logarithms in the regime of the theorem. A single decoding
argument ties every quorum to one integer vector $x$ with $Ax=u\bmod q$ and
bounds the norm of the integers themselves. The difficulty for privacy is that
changing a column in the proof also changes what a server can be asked to read.

In version 1.0.0~\cite{previous} decryption and share requests were classical.
Here one query can address several rows in superposition. Even two slots that
decode to the same row may give the server different witnesses for its reply.
We must compare the randomized proofs in that superposition without recording
which row the caller requested. Our separate construction for general NP~\cite{general}
uses a reusable common reference string (CRS). For short vectors we rely instead
on honest receiver initialization with erasures and on statistical witness
indistinguishability of the internal check under the key changes in
Section~\ref{sec:3.4}.

\paragraph{Main theorem.}
Assume quantum hardness of the classical-sample plain decision-LWE law in
Section~\ref{sec:2} for polynomially many samples. For the relation,
registration rules and finite resource bounds of Sections~\ref{sec:1.1}
and~\ref{sec:1.2}, the construction in Sections~\ref{sec:3} through~\ref{sec:5}
gives reusable VE-qCCA2 and TVE-qCCA2 with the following guarantees.
All honest algorithms operate on classical strings. Challenges and
disclosures remain classical even when secret queries are coherent.
\begin{itemize}
\item \emph{Exact recovery.} Every honest setup tape gives perfect completeness,
pointwise soundness, exact straight-line extraction and agreement of all
accepted quorums, even on quantum-selected inputs. This part is unconditional.
\item \emph{Bit lengths.} For fixed or polylogarithmic committees and
$\chi=O(k)$ the complete ciphertext has
$\widetilde O(n(n+r+d)+|X|)$ bits. For linear instance and witness
dimensions $r,d=O(n)$ (also $r,d=\widetilde O(n)$) and $|X|=\widetilde O(n^2)$
including public context, ciphertexts and shares are quadratic up to
logarithms. The receiver public key remains cubic, $\widetilde O(n^3)$.
The graph constants in Appendix~\ref{sec:A} preclude practical parameters.
\item \emph{Privacy.} Let $p_b$ be the probability of output one on side $b$
of the game. Write $g(B)$ for the probability that a quantum decision test
outputs one on the genuine input minus its probability on the uniform input.
For each fixed sign $\sigma=\pm1$ there is a uniform test with
\begin{equation*}
 \sigma(p_0-p_1)\le 16g(B_\sigma),\qquad
 |p_0-p_1|\le16\max_{\sigma=\pm1}|g(B_\sigma)|.\tag{1}\label{eq:1}
\end{equation*}
Each test takes one ordinary decision input and uses at most one forward
execution of the adversary, without inverse access or a second copy of its
state. The guessing convention $2\Pr[\mathrm{correct}]-1=p_1-p_0$ uses
$\sigma=-1$. The maximum asserts existence without a sign-estimation run.
\item \emph{Simulation and extraction.} Section~\ref{sec:9} gives the same
privacy coefficient for a witness-free challenge simulator. The separate
fresh extraction experiment has failure probability at most
$4g(B_{\mathrm{ext}})$, even with intervening coherent queries. Both final
inequalities have zero additive error. Section~\ref{sec:8} accounts for
positive intermediate statistical costs by using more samples of the same
decision law. The constants bound probability gaps, not time or sample counts.
\end{itemize}

\subsection{Instances, registration and the privacy game}\label{sec:1.1}

All logarithms are binary. Let
\begin{equation*}
 k=\max(8,\lceil\log n\rceil),\quad L=2^k,\quad n\ge2 .
\end{equation*}
An instance $X$ includes $A\in\mathbb Z_q^{r\times d},u\in\mathbb Z_q^r$, the dimensions,
modulus and integer bound $\beta$, and may include public context. We allow $1\le r,d\le L^2$,
$2\le q\le L^4$ and $0\le\beta\le L^4$. The relation is
\begin{equation*}
 \mathcal R_{\mathrm{short}}(X,x)=1\iff
 x\in\mathbb Z^d,\quad Ax=u\bmod q,\quad \sum_{j=1}^d x_j^2\le\beta^2.
\end{equation*}
The infinity-norm variant replaces the last inequality by $\max_j |x_j|\le\beta$.
The public instance fixes the norm by a single bit. An encoding of $x$ lists the $4k+2$
low-first bits of each $x_j+L^4$. For $x_j=L^4$ the shifted value is $2^{4k+1}$, one above the
maximum representable with $4k+1$ bits. The encoding is injective on the entire closed ball.
The bit length is $b=d(4k+2)$. The output is the integer vector, not its reduction modulo $q$.

The public roster is fixed before the game. It has polynomially many registrations, $N$ in all, with
$1\le t_u\le c_u\le L^2$ for receiver $u$ (locally $t,c$). Ordinary encryption has
$t=c=1$. Receiver $u\in\{1,\ldots,N\}$ has identifier $u-1$ encoded in
$\lceil\log(N+1)\rceil$ bits. Keys are independent. Classical registration requests
access this roster; they do not select new setup laws. Also fixed in advance are public,
uniformly polynomial-time computable budgets for the circuit, register widths, successful
challenges $C$ and secret calls $q_o$, and the public width parameter $\chi$ of Section~\ref{sec:1.2}.
Thus the sample count in \eqref{eq:22} is known before any request.

The trusted initializer erases every tape except the stated retained data. In
the real extraction experiment it privately saves the column secrets of Section~\ref{sec:5} as
well. The extractor is independent of the decrypting quorum and never interacts with the
sender. Its output is the exact application witness $x$. We make no encryption-coin recovery
claim. Section~\ref{sec:9} addresses fresh ciphertexts after simulated challenges.

A single secret bit $d_{\mathrm{LR}}\in\{0,1\}$ controls all successful challenges. A
challenge specifies a receiver, the same public $X$ for both alternatives and two valid
witnesses. A challenge is legal only with fewer than $t$ disclosed indices at that
receiver. The challenger freshly encrypts the selected witness and logs the exact pair
(registration, entire ciphertext). Requests may repeat and interleave arbitrarily.
A disclosure returns the server's full retained state unless adding that server would
reach threshold at a previously challenged registration. Successful disclosures are
permanent and repetitions agree. A never-challenged registration may be fully disclosed.

\paragraph{Canonical format.}
Exact exclusion requires a unique byte string. We encode unsigned words low bit first
at fixed width, signed values as in Section~\ref{sec:5.2} and variable strings as
$1^{|a|}0a$, with minimal binary counts in variable fields. Type tags are distinct and
arrays in lexicographic order. The public parameters, registration and $X$ determine
all widths, including the relation layout and the $b_T$ tag rows of Section~\ref{sec:4}.
Zero forms remain in the layout. One uniform compiler follows fixed expansion, scan and
port orders, padding shorter paths with ignored reads of the first input bit. The parser
checks sizes against the available string before allocation and rejects unused codes,
inconsistent dimensions, extra bytes and alternate padding. The signature covers the
identifier and context. Residues use the indicated moduli; inequalities concern integers.

\subsection{Coherent secret queries and finite resources}\label{sec:1.2}

Only the secret ports offer log-masked, address-preserving XOR access. In particular,
the log records issued ciphertexts, not the addresses of decryption queries.
Challenges, registrations, disclosures, their replies and the final bit are classical. A
uniform polynomial-time quantum adversary can keep private quantum memory throughout. All
resource bounds count the complete interactive circuit, including register widths and any
classical processing. All public algorithms, including encryption with chosen coins, are
locally computable coherently. There is no sender-state or erased-tape access. Invalid
classical requests give failure and leave logs unchanged. We call the game with $t=c=1$
VE-qCCA2 and its threshold form TVE-qCCA2. In this interface $d$ denotes an address, not the
dimension of the witness.

At \emph{every} prefix, before, between and after challenges, the oracle acts on arbitrary
entangled input and an arbitrary answer register by the map
\begin{equation*}
       |d,z\rangle\longmapsto |d,z\mathbin{\oplus}
                         \mathsf{enc}(F_{\mathcal L,\omega}(d))\rangle .
\end{equation*}
Here $\mathcal L$ is the current classical log. The address $d$ includes the operation,
registration, index or ordered quorum of $t$ distinct indices, and the \emph{entire}
ciphertext. A query may superpose all these fields and carry an optional external control.
The control is not part of $d$, the log key or the coin address. A disabled control acts
as the identity even on an invalid address. The operations are deterministic full \textsf{Dec},
deterministic recovery of a server's decoded row, and randomized \textsf{Share} including the
public share proof. For \textsf{Dec} and row recovery the map is a fixed unitary at this
prefix. Each \textsf{Share} call uses \emph{one fresh private random tape} $\omega$ shared
across the superposition as specified below. No query, challenge-comparison bit, output or
work register is measured by the oracle. It returns no private workspace and writes nothing to
the log. Each circuit has fixed register sizes, canonical length and zero padding, and a
distinct encoding of $\perp$. The answer register must accommodate the public size bound
unless a public size test returns $\perp$ for insufficient width. All unused codes give
$\perp$.

The oracle returns $\perp$ on invalid requests and on exactly the logged (registration, ciphertext) pairs,
at \emph{all} indices and quorums. The exclusion is applied reversibly, including on
superpositions containing a logged pair. In particular, prior decryptions of strings later
challenged, changes to any ciphertext field and use at another receiver are covered. Honest
secret operations are specified in Section~\ref{sec:5}. All classical functions at a secret
port are implemented by reversible evaluation, XOR and complete uncomputation. A deterministic
time-bounded computation can retain its intermediate configurations, copy the answer by XOR
and reverse the steps, with polynomial overhead.

Our claim concerns this interface, not all quantum challenge models; compare
\cite{boneh,chevalier,bgs}. Restricting requests gives the single-key, single-challenge
game; requiring zero support on forbidden addresses is another restriction.
Public XOR corrections using the log can replace the failure word by a fixed dummy or
flag, or cancel it for identity on excluded branches. For an output mask $v$, the target
$2^{-a/2}\sum_{z\in\{0,1\}^a}(-1)^{v\cdot z}|z\rangle$ supplies phase access to the $a$-bit
answer. Before the first challenge the log is empty. An adversary can locally test for
the forbidden subspace and abort. The masked game allows arbitrary amplitude there,
but no superposition challenge issuance or coherent corruption log.

The private tape of \textsf{Share} must specify how coins at two addresses are related.
For address $d$ the prefix-free word $1^{|d|}0d$ extended by zeros is denoted by $a(d)$.
Proof coin number $j$ is
\begin{equation*}
         b_j\ \oplus\ \bigoplus_i M_{ji}a(d)_i,
\end{equation*}
where $b,M$ are independent fair bits of $\omega$. Index the tape by a fixed polynomial
pairing of nonnegative integers, with column zero for $b$ and the address bits numbered from
one. Only polynomially many positions are needed at any fixed register width, using a
polynomial bound for the proof tape and ignoring surplus bits. For a single address this gives
independent fair coins. For two distinct addresses each pair of bits is uniform by the
independent offset and one differing input position. Rows are independent. This also works if
the same address appears with different external controls, by using the same coins for it.
Thus one shared tape gives the same \emph{averaged one-call quantum channel} as independent
coins per distinct address, as proved in Section~\ref{sec:7.1}. The master tape is private and
refreshed even on repetitions. Supplying that tape to the caller would be a different
interface.

\paragraph{Finite domain.}
The polynomial bound $C\le 2^{k^2}$ is a \emph{global cap} on successful challenges across all $N$
registrations combined. Each receiver can receive all $C$ challenges. The reduction therefore
preallocates $C$ labels per receiver, a conservative local budget of $NC$ labels in total.
These are local coins, not $NC$ successful challenges. Let $q_o$ bound the total number of
secret oracle slots, padding by disabled calls if needed. Key generation uses a public integer
$\chi$ with default $\chi=k$ and range $k\le\chi\le k+4n$. For the finite privacy inequality
require
\begin{equation*}
                  q_o\le 2^{256k\chi}\quad\text{or}\quad q_o\ge 2^D,
                  \qquad D=512nk .
\end{equation*}
The second range is covered directly by Section~\ref{sec:8}. The default scheme needs no clock
and covers \emph{every polynomial} for all sufficiently large $n$. To cover a specified
polynomial clock even at exceptional finite parameters one can set
$\chi=\min(k+4n,\max(k,\lceil\log(1+q_o)/(256k)\rceil))$.
At the cap $256k\chi\ge 2D$. This choice is $O(k)$ for each polynomial clock, as assumed in
the asymptotic length claims. We give the explicit dependence on $\chi$ below. This finite
condition is used only to fit the correction probabilities into one decision test. Honest
correctness and extraction have no query bound.

\subsection{Why coherent queries change the proof}\label{sec:1.3}
On an honest key, a large rounding error in even one column causes many
local distance tests to fail. The public challenge rules out acceptance
with that many bad groups. Once rounding is consistent, polynomial identities
certify the assignment decoded from the very same columns. This implication
holds pointwise, before any choice of query model.

For privacy we vary the assignment under selected uniform keys while preserving
the retained slots. Statistical witness indistinguishability justifies this step.
To pair the challenge sides exactly, we still have to replace the service reading
those slots by one reading a reference slot, without changing disclosures.

\paragraph{Recording a query changes its channel.}
On a classical query the reduction could inspect the ciphertext and stop
at the first exception. For an address $(|0\rangle+|1\rangle)/\sqrt{2}$ with
equal answers on both branches, a final Hadamard returns zero with certainty.
If a monitor keeps orthogonal records distinguishing the two addresses,
the probability falls to $1/2$. Even a bound obtained from measuring a
random query need not preserve the loss. For two XOR oracles differing only
on a projector $P_s$ at call $s$, a common prefix state $\psi_s$ gives the
hybrid bound, for $q_o>0$,
\[
 4\sum_s\|P_s\psi_s\|\le
 4q_o\sqrt{q_o^{-1}\sum_s\|P_s\psi_s\|^2}.
\]
The random-query measurement gives the probability under the square root.
We use this bound only for statistical costs. Section~\ref{sec:6} classifies
addresses reversibly and clears its work. Only a classical submission can
trigger the stop in Section~\ref{sec:9.1}.

\paragraph{One response filter is not enough.}
The first filter passes every classified collision simultaneously on
genuine samples. For a uniform table and a fixed collision, the passing
probability is $\rho_f=2^{-1024k\chi}$. At the default $\chi=k$, the
amplitude $2^{-512k^2}$ can be much larger than the accounting unit
$2^{-512nk-1}$. Repeating the filter $D$ times reduces the remainder, but
charging one decision gap per repetition would lose a factor growing with
$n$. Instead, one arm of an interference experiment prepares a local
uniform table conditioned on passing at the selected address. The other
arm uses an unrestricted table. Their inner product pairs equal table
indices, with a factor $1/\sqrt{\rho_f}$ supplied by normalization. This
factor lets us sample every signed contribution with weight
$2\sqrt{\rho_f}$ in one forward run. Tests 1 through 6 report the adversary's
bit. Test 7 instead reads the interference between the arms, randomizing the
output as specified in the derivation of \eqref{eq:Q1} through~\eqref{eq:Q5}.
It samples a term of a sum, not a guess at a successful query.

\paragraph{Classical marginals do not specify a share oracle.}
For a fair private bit $b$, the maps $d\mapsto b$ and $d\mapsto b\oplus d$
have identical output laws at each one-bit address. With input
$|+\rangle|-\rangle$, their XOR oracles give opposite outcomes when the
first qubit is measured in the Hadamard basis. The affine tape convention
in Section~\ref{sec:1.2} fixes the joint law at every pair of addresses.
This suffices because a density-matrix block involves only two addresses.
The independent table in Section~\ref{sec:7.1} describes the averaged
channel; the server never constructs it.

\subsection{Related work and comparison}\label{sec:1.4}

Camenisch and Shoup~\cite{camenisch} gave verifiable encryption (VE) with
chosen-ciphertext security. For lattices, Lyubashevsky and Neven~\cite{neven}
gave a one-shot construction, and Lyubashevsky, Nguyen and
Plan\c{c}on~\cite{plancon} treated Euclidean shortness with an explicit VE
application. Table~\ref{tab:proofs} distinguishes an exact norm predicate from
the guarantee that every accepted ciphertext on every honest key yields a
qualifying vector. Here that guarantee is unconditional; fresh extraction
after simulated issuance requires a separate reduction.

Superposition decryption is well established~\cite{boneh}. Alamati and
Maram~\cite{alamati} obtain qCCA-secure public-key encryption (PKE) from LWE.
Here even the randomized proofs of threshold shares are available coherently,
with a constant privacy coefficient for VE and TVE. Challenges remain classical,
a restriction central to the comparisons in Table~\ref{tab:access}.

\clearpage
\begin{table}[!ht]
\caption{Relations, proof systems and verification guarantees.}\label{tab:proofs}
\medskip
\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}L{.255\textwidth}L{.25\textwidth}Y@{}}
\toprule
\textbf{Work} & \textbf{Object} & \textbf{Relevant guarantee or distinction} \\
\midrule
Camenisch and Shoup~\cite{camenisch} & Discrete logarithms and representations & Practical CCA-secure VE and verifiable decryption. \\ \addlinespace[4pt]
Lyubashevsky and Neven~\cite{neven} & One-shot lattice VE & Negligible proof soundness error and relaxed decryption, rather than a pointwise implication. \\ \addlinespace[4pt]
Ling, Nguyen, Stehl\'e and Wang~\cite{ling} & Inhomogeneous SIS in the maximum norm & Statistical zero knowledge without a witness-length gap; application to plaintext knowledge. \\ \addlinespace[4pt]
Ling, Nguyen and Wang~\cite{group} & Lattice group signatures & Statistical knowledge argument for a valid message--signature pair. \\ \addlinespace[4pt]
Esgin, Nguyen and Seiler~\cite{esgin} & Modular linear equations & Exact proofs for ternary solutions, a restricted shortness condition. \\ \addlinespace[4pt]
Lyubashevsky, Nguyen and Seiler~\cite{shorter} & Lattice zero knowledge & One-time commitments reduce proof length. \\ \addlinespace[4pt]
Bootle, Lyubashevsky, Nguyen and Seiler~\cite{amortization} & Exact LWE proofs & Amortization by direct lattice methods and Reed--Solomon proximity tests. \\ \addlinespace[4pt]
Lyubashevsky, Nguyen and Plan\c{c}on~\cite{plancon} & Short vectors and VE & Direct algebraic proofs with improved Euclidean norm treatment. \\ \addlinespace[4pt]
Bootle, Lyubashevsky, Nguyen and Sorniotti~\cite{credentials} & Anonymous credentials & A common proof framework for credentials, blind signatures and group signatures. \\ \addlinespace[4pt]
Fang et al.~\cite{fang} & Bimodal-Gaussian lattice VE & A smaller proof with weaker soundness than in~\cite{neven}. \\ \addlinespace[4pt]
Peikert and Shiehian~\cite{peikert} & General NP NIZK & Plain LWE with correlation intractability and common strings. \\ \addlinespace[4pt]
Katsumata~\cite{katsumata} & Extractable lattice NIZK & Straight-line extraction in the quantum random-oracle model. \\
\midrule
Peng and Wu~\cite{general} & VE for all NP & General circuits with a reusable CRS; a different relation and setup. \\ \addlinespace[4pt]
Peng and Wu~\cite{previous} & Short-vector VE, version 1.0.0 & Receiver-local setup, pointwise extraction and classical CCA2 queries. \\ \addlinespace[4pt]
This work & Bounded integer solutions to $Ax=u\bmod q$ & Exact on honest keys; internal algebraic check, no external NP-NIZK, global CRS, ROM or QROM. \\
\bottomrule
\end{tabularx}
\end{table}

The direct algebraic check, tree, selector and finite comparison build on
the classical construction of Qian Peng and Peiwei Wu, version
1.0.0~\cite{previous}. The private projection is from their companion
work on setup-free CCA2 encryption~\cite{projection}; the separate general-NP
construction~\cite{general} uses a reusable CRS. The selector and finite
accounting arguments also appeared in unpublished working notes. We prove
both here, together with the projection identity. The changes for coherent
access are the wider hash, the affine share tape and the reversible
comparisons in Sections~\ref{sec:6} through~\ref{sec:8}. The comparison concerns this
combination of properties, not priority for any individual component.

\clearpage
\begin{table}[!ht]
\caption{Access models and reduction guarantees. Different rows need not be comparable.}\label{tab:access}
\medskip
\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}L{.255\textwidth}L{.25\textwidth}Y@{}}
\toprule
\textbf{Work} & \textbf{Primitive or interface} & \textbf{Relevant guarantee or boundary} \\
\midrule
Han, Liu, Wang and Gu~\cite{han} & Adaptive multi-user LWE PKE & Almost-tight standard-model loss quadratic in the security parameter, independent of user and ciphertext counts. \\ \addlinespace[4pt]
Boneh and Zhandry~\cite{boneh} & Quantum CCA & Allows superposition queries to decryption of classical ciphertexts. \\ \addlinespace[4pt]
Chevalier, Ebrahimi and Vu~\cite{chevalier} & Quantum challenge models & Distinguishes classical challenges from stronger quantum challenges. \\ \addlinespace[4pt]
Benedikt, Gagliardoni and Struck~\cite{bgs} & Type-2 oracles for PKE & We use the masked XOR interface of Section~\ref{sec:1.2}, not a type-2 challenge. \\ \addlinespace[4pt]
Alamati and Maram~\cite{alamati} & Quantum CCA PKE & Includes an LWE instantiation via quantum adaptive trapdoor functions. \\ \addlinespace[4pt]
Abdolmaleki et al.~\cite{simulation} & Quantum simulation soundness & CRS-based NIZKs and a quantum Naor--Yung application. \\ \addlinespace[4pt]
Lang, Leuther and Lucks~\cite{lang} & Authenticated encryption & Composition with superposition access rather than threshold VE. \\ \addlinespace[4pt]
Boudgoust, del Pino, Lapiha and Prest~\cite{kem} & Lattice threshold KEM & Concrete IND-CCA security with verifiable key-extraction shares. \\ \addlinespace[4pt]
Hwang, Katsumata, Min, Niot and Song~\cite{hwang} & Threshold Regev PKE & Adaptive hint-MLWE, noninteractive decryption and certain partial decryptions of challenges. \\ \addlinespace[4pt]
Takahashi and Zaverucha~\cite{takahashi} & MPC-in-the-head VE & Separates proof and encryption computation; post-quantum application. \\ \addlinespace[4pt]
Lindell and Segev~\cite{lindell} & MPC-in-the-head preprocessing & Publicly verifiable encryption for Bitcoin private-key backup. \\ \addlinespace[4pt]
Griffy et al.~\cite{distributed} & Threshold lattice proofs & Distributed exact relations and ROM simulation extractability, not a randomized decryption-share oracle. \\
\midrule
This work & Coherent decryption and private-tape shares & Classical challenges and disclosures; exact logged-pair exclusion; separate losses 16 and 4. \\
\bottomrule
\end{tabularx}
\end{table}

Hwang et al.~\cite{hwang} allow certain partial decryptions of the challenge
in their simulation-based model. Here the exact logged registration and
ciphertext pair is excluded at \emph{every} secret port, including a
single row or share, even below threshold. Disclosure of fewer than $t$
retained server states is a separate classical operation. Coherent access
to other ciphertexts does not imply security for those excluded queries.

In the adaptive multi-user setting of Han et al.~\cite{han}, independence
from user and ciphertext counts is compatible with a loss growing with
the security parameter. Our constants refer to the probability gaps in
\eqref{eq:1} and~\eqref{eq:24} for the specified decision input. The number
of samples in~\eqref{eq:22} still depends on the registration, challenge
and query budgets. In particular a constant coefficient does not imply a
constant overhead in the work of the reduction.

\clearpage
\section{Arithmetic and the decision assumption}\label{sec:2}

Three moduli enter the same check. The instance specifies a congruence,
the proof has to enforce integer bounds without wraparound, and the ciphertext
must leave room for rounding. We use the following parameters:
\begin{equation*}
\begin{aligned}
 w&=512k,& Q&=2^w=L^{512},& D&=nw,& g_0&=(n+1)w,\\
 l&=48k,& P&=2^l=L^{48},& \Delta&=Q/P,& \eta&=L^2,\\
 m&=128g_0,& W&=L^{160},&
 h&=8\chi D,& J&=k^2.
\end{aligned} \tag{2}\label{eq:2}
\end{equation*}
Write $G=I_{n+1}\otimes (1,2,\ldots,2^{w-1})$, $e$ for the last unit vector, and $[z]$ for the
$g_0$ digits satisfying $G[z]=z$ for any residue column. Secret digits are canonical
as well. The symbol $g_0$ counts digits, distinct from the signed gap $g$.

The only computational assumption is quantum hardness of the following decision problem for
polynomially many samples. One decision input consists of independent uniform
$a_i\in\mathbb Z_Q^n$ with responses $s^Ta_i+\epsilon_i$ or independent uniform responses. The
single $s$ is uniform and the independent errors are sums of $2\eta$ fair bits minus $\eta$.
This is the exact bounded centered-binomial assumption. There is no change of law or
worst-case hardness assertion. A \emph{genuine} width-$m$ key $K$ stacks these $a_i$ and their
responses as columns. Its secret $s$ fits if $\|(-s^T,1)K\|_{\infty,Q}\le\eta$, using least
circular distances.

Several receivers must share one decision input without sharing a decryption secret.
We partition the sample rows into disjoint blocks and add $a_i^T v$ to each response,
with a fresh uniform $v$ for each independent secret block. Even with the original
secret fixed, the resulting block secrets have the product uniform law, the same
for every original secret. Independent uniform responses retain their joint law.
Repeated calls for one secret reuse its shift but always consume new sample indices.

A commitment to $b'\in\mathbb Z_P$ is
\begin{equation*}
             E_K(b';r')=Kr'+\Delta b'e\bmod Q .
\end{equation*}
Ordinary seeds are $m$ independent fair bits. A fitting secret lets us round the
residual $(-s^T,1)U$ to the nearest of the $P$ centers $\Delta b'$ on the circle, resolving a
tie by the smaller digit. Decoding a bit requires a result in $\{0,1\}$. For seed
coordinates of absolute value at most $b_s$ the error is at most $mb_s\eta$. Both
arithmetic checks use the same parameters. Here $T_c$ counts steps in an integer code. The
local and global residual tolerances are $B$ and $\mathcal E$, respectively;
the upright letter E below names a key setting, not a tolerance.
\begin{equation*}
 \lambda=64k,\qquad T_c=2\lceil\log g_0\rceil,\qquad
 B=3mW\eta,\qquad \mathcal E=256^{T_c}B .
\end{equation*}
We will use
\begin{equation*}
 \begin{gathered}
 T_c\le8k,\quad 128^{T_c}\le L^{56},\quad B\le L^{168},\quad
 \mathcal E\le L^{232},\quad L^{84}\mathcal E<\Delta/2,\\
 2m L^{80}\eta < \Delta,\qquad
 g_0^2\eta L^{200}<Q/2.
 \end{gathered} \tag{3}\label{eq:3}
\end{equation*}
Indeed $w,\lambda,l\le L^2$, $D\le L^3$, $g_0\le L^4$, $h,m\le L^5$, $J\le L$ and
$\Delta=L^{464}$. All these estimates hold starting at $k=8$. The enlarged seed box costs
$160k$ bits per mask seed coordinate. It does not change the noise law of the decision input.

For a uniform key and independent binary seed $r'$ with side data $Y$ independent of the key
jointly with the seed,
\begin{equation*}
 \mathbb E_K{\mathrm{TV}}((Y,Kr'),(Y,U_{\mathrm{unif}}))
 \le \tfrac12\sqrt{2^{g_0}\mathbb E_Y\sum_a\Pr[r'=a\mid Y]^2}. \tag{4}\label{eq:4}
\end{equation*}
Indeed, distinct binary seeds have a coordinate whose difference is a unit. The
conditional collision probability averaged over the key is therefore at most $2^{-g_0}$
plus the conditional input collision probability. Subtracting $2^{-g_0}$ gives the
mean sum of squared deviations from uniform. Two applications of Cauchy--Schwarz
give \eqref{eq:4}: the first sums over outputs, the second averages over keys and side data. Write
$\delta_K$ for the fixed-key distance with a fresh ordinary seed and no side data. Its
expectation is at most $2^{(g_0-m)/2}/2$. Translation by a message has no cost.

\section{An arithmetic check using coded linear combinations}\label{sec:3}

The verifier sees columns, not their rounded values. To certify the latter
without sending fresh encryptions, we test public linear combinations of the
original columns. The layouts of Section~\ref{sec:5} have $V$ variables, $R$ linear rows and $F$ products over
$\mathbb Z_P$,
\begin{equation*}
 Mv=b_0,\qquad v_{i_j}v_{i'_j}=v_{a_j}\quad (1\le j\le F). \tag{5}\label{eq:5}
\end{equation*}
Every intended bit has the product equation $v_i^2=v_i$. In $\mathbb Z_{2^l}$ this enforces a
bit exactly since one of two consecutive integers is odd. This convention applies to the
original layout. Some extra columns introduced below encode general residues. We have
$V,R,F<L^{32}$. Let $\kappa\le L^5$ count distinct public key indices in a check,
including its table index exactly once even when it also serves as an auxiliary key.
Coincident matrices at different indices count separately. The canonical layout of
Section~\ref{sec:1.1} fixes the program; the sender supplies no encryption circuit.

\subsection{Columns, masks and local openings}\label{sec:3.1}

The layout assigns one base index to each variable and designates $K_*$ as table key
($K_S$ for the share check). In order of key index, word and bit position, each secret
bit $\xi_j$ contributes a public matrix
\begin{equation*}
                         B_j=B_j^0+\xi_j G . \tag{6}\label{eq:6}
\end{equation*}
All columns in the $B_j^0$ of one check are independent decision samples conditional on the
\emph{same} fresh evaluation secret $s'$. Together with genuine bases this is setting E. It
also works with the certified bases in Section~\ref{sec:5}. In setting I the $B_j$ are
independent uniform. Some bases will also be made uniform in the privacy proof.

The prover extends $v$ with quotient coordinates as in Section~\ref{sec:3.2}, obtaining
$\bar v$ of length $\bar V$. It sends \emph{one} global column per coordinate,
\begin{equation*}
                 U_i=E_{K_i}(\bar v_i;r_i)
\end{equation*}
with independent ordinary seeds. Every test group $j$ uses $a_j^{\mathrm{loc}}$ local columns,
each of the form
\begin{equation*}
\begin{gathered}
 C_h=\sum_{i:K_i=K(h)} c_{hi} U_i,\quad
 x_h=\sum_i c_{hi}\bar v_i\bmod P,\\ r'_h=\sum_i c_{hi} r_i
 \quad\text{with the seed sum taken over the integers}.
\end{gathered}
\end{equation*}
The group index on $h$ is implicit. Equality of keys in this sum means equality of the public
key \emph{indices}, even if two matrices happen to coincide. Coefficients outside this index
are zero. The verifier computes $C_h$ from the global columns. No such column is sent again.
The $c_{hi}$ are public nonnegative integers with row sums at most $L^{84}$. Thus
$C_h=E_{K(h)}(x_h;r'_h)$ honestly, including any wrap modulo $P$. A group requires a public
list of $b_j^{\mathrm{loc}}$ scalar quadratic or linear equations $q(x)=0$ over $\mathbb Z_P$.
Some groups have no equations.

Each group has $\lambda$ independent copies of a binary check on common
global and local columns. Suppressing the group and copy indices, we write
$h$ for a local column index and $d$ for a bit position within a residue. In each copy the prover sends masks
$F_h=E_{K(h)}(\mu_h;u_h)$ with independent uniform
$\mu_h\in\mathbb Z_P$ and $u_h\in[0,W-1]^m$. For each equation write
\begin{equation*}
 q(x)=q_0+q_1(x)+q_2(x),\qquad
 \mathcal B(t,\mu)=q_2(t+\mu)-q_2(t)-q_2(\mu)=\sum_h t_h b_h(\mu)
\end{equation*}
with homogeneous parts of degrees one and two. Monomial expansion works even for squares
in even characteristic. All offsets $\omega_{hd}$ but the last are uniform; the last solves
\begin{equation*}
             \sum_{h,d}\omega_{hd}=q_2(\mu)-q_1(\mu) .
\end{equation*}
For each $h$, $0\le d<l$, the prover sends commitments under the
table key with independent ordinary seeds to \emph{both} entries
\begin{equation*}
                 \omega_{hd}-2^d b\, b_h(\mu),\qquad b=0,1.
\end{equation*}
Offsets are independent across equations and copies. There is at least one local column if there is
an equation, allowing zero linear forms. These masks and tables for all copies, together with
$U$, constitute the first message.

\begin{itemize}
\item On zero the prover opens every $F_h$ to $\mu_h,u_h$ and opens all table entries. The verifier reads $\omega_{hd}$ from entry zero and checks the formulas and sums.
\item On one the prover opens $F_h+C_h$ to $t_h=\mu_h+x_h\bmod P$ with seed $u_h+r'_h$ in $[0,2W-1]^m$. It opens one entry per pair, indexed by bit $d$ of $t_h$. For each equation the verifier checks that $q(t)$ plus the sum of the selected entries is zero.
\end{itemize}

The reply lists revealed residues and seeds in canonical order. The verifier checks
every opening, range and binary table seed, including the narrower $[0,W-1]^m$ range
on zero. On an honest one-response the offsets cancel the mask terms:
\begin{equation*}
 q(t)+q_2(\mu)-q_1(\mu)-\mathcal B(t,\mu)=q(t-\mu)=q(x)=0 .
\end{equation*}
The seed ranges follow from $L^{84}<W$. This proves completeness for each bit, even at
arbitrary public matrices.

\paragraph{Private predicates.}
In E a group is bad if some $C_h$ has residual farther than $B$ from every center, or the
nearest decoded residues of its $C_h$ fail any local equation. The prediction for a copy is zero if
every $F_h$ residual is within $mW\eta$ of a center and the masks so decoded and all decoded
table entries obey the zero formulas, and one otherwise. Nearest-center decoding applies even
to table columns without a small opening. These predicates need only the base secrets, public
data and first message.

An accepting zero forces prediction zero. For an accepting one with prediction zero the
residual of $C_h$ lies within $2mW\eta+mW\eta=B$ of $\Delta(t_h-\mu_h)$ by subtraction. Each
selected table entry must decode as opened. The checked sums give $q(t-\mu)=0$ for every
equation. Hence \emph{on any bad group, every accepted bit equals its prediction}. This
assertion assumes no opening of a global column.

\subsection{Polynomial and distance groups}\label{sec:3.2}

The polynomial tests need interpolation points whose differences are units, even
though the coefficient ring has zero divisors. We first recall why a binary irreducible
exists in each positive degree $a$. Successive quotients by irreducible factors adjoin
roots until $X^{2^a}-X$ splits. Its derivative is
one and its $2^a$ distinct roots form a field by closure under Frobenius, addition,
multiplication and inversion. A point of degree $j$ generates a subfield of size $2^j$ by
polynomial division, so $j$ divides $a$ by vector space dimensions. All such points satisfy
$X^{2^j}=X$ by the order of the multiplicative group. For $a\ge2$, the union over
$1\le j\le\lfloor a/2\rfloor$ has size at most $\sum_j 2^j<2^a$. A remaining point has degree
$a$, giving the desired minimal polynomial. Degree one is immediate.

We fix the first monic binary irreducible of degree $\lambda$ in coefficient order.
Trial division suffices in polynomial time since $2^\lambda=L^{64}$. Write $\mathbb K$ for the
resulting field of size $2^\lambda$ and
\begin{equation*}
             \mathcal R=\mathbb Z_P[Z]/(\widehat f(Z))
\end{equation*}
for the ring obtained by lifting the modulus polynomial coefficientwise to zeros and ones.
In the power basis, each field point lifts by its binary coefficients to the ring. Two
different lifted points have unit difference. Indeed an inverse modulo two lifts by the finite
geometric series for the nilpotent error in $2\mathcal R$. The Vandermonde determinant for any
list of distinct such points is therefore a unit. A polynomial of degree below $d'$ vanishing
at $d'$ of them is identically zero, even with zero divisors. All point lists are in
increasing binary order, with disjoint lists wherever disjointness is specified. The two lists
below need $R+3F+g_0<L^{64}$ points.

\paragraph{Polynomial groups.}
Denote the $R$ linear row discrepancies by $L_i(v)$ in row order starting at zero. Form
$\mathcal L(X')=\sum_{i=0}^{R-1}L_i(v)(X')^i$ over $\mathcal R$. For the products interpolate
three polynomials $A_1,A_2,A_3$ of degree below $F$ at the first $F$ lifted points $\alpha_j$
with values $v_{i_j},v_{i'_j},v_{a_j}$ respectively. Write $D_F(X')=\prod_j(X'-\alpha_j)$. For
a satisfying assignment,
\begin{equation*}
                      A_1 A_2-A_3=D_F H_0 . \tag{7}\label{eq:7}
\end{equation*}
Indeed, the remainder on division by the monic polynomial vanishes at the $F$ points
and is zero by the unit Vandermonde argument. The quotient has degree at most $F-2$.
Its $F-1$ coefficients, each $\lambda$ scalar residues, extend the assignment under $K_*$. For $F=1$ take
$H_0=0$. For $F=0$ omit the product test and quotient. Thus
$\bar V=V+\lambda\max(0,F-1)<L^{35}$.
Extraction need only use the received quotient coordinates as decoded, with no assertion about
their generation.

At the next $R+2F+g_0$ distinct lifted points $\tau$ take one group each. Require
$\mathcal L(\tau)=0$ and
\begin{equation*}
            A_1(\tau)A_2(\tau)=(A_3+D_F H_0)(\tau).
\end{equation*}
Omit empty families. The four indicated quantities (linear discrepancy, first factor, second
factor, right side) are affine forms over the public ring in scalar coordinates of $\bar v$.
Each expands into $\lambda$ scalar forms. Splitting each linear part by indexed base key
gives the local columns, with canonical coefficients in $[0,P-1]$. The public constants
enter \emph{inside the local equations}. Summing the pieces, multiplying in the power basis
and reducing modulo $\widehat f$ gives at most $2\lambda$ scalar equations of degree at most
two on at most $4\lambda\kappa$ local columns. No linear discrepancy or individual factor is
opened in the clear. Each coefficient row sum is at most $\bar V P<L^{84}$.

\paragraph{Distance groups.}
Interpolation alone cannot justify rounding a linear combination term by term.
For each key with $v_K$ global columns, we pad the list with zero columns to the least power of two
\begin{equation*}
                   M_K' \ \ge\ \max(v_K,2^{56}g_0).
\end{equation*}
For this length, the deterministic integer matrix $A_{\mathrm{c}}$ of Appendix~\ref{sec:A}
defines the lists
\begin{equation*}
            A_{\mathrm{c}}^t U^{(K)},\qquad 0\le t\le T_c ,
\end{equation*}
one group per coordinate, with that single local column and no equations. Here $A_{\mathrm{c}}$ acts on
the \emph{index} of a column, by integer summation modulo $Q$. Zero padding introduces no new
commitments. The row sums are at most $128^{T_c}\le L^{56}$. The distance groups precede the
polynomial groups, ordered by key, time and coordinate.

\paragraph{Deterministic implication.}
If fewer than $g_0$ groups are bad, all global columns lie within $\mathcal E$ of their
decoded centers. To see this, reduce each residual modulo $\Delta$. This homomorphism from
$\mathbb Z_Q$ measures precisely the error to the closest center by distance to zero in
$\mathbb Z_\Delta$. For one key the tested residuals are the integer code of this vector. By
Appendix~\ref{sec:A} a coordinate farther than $256^{T_c}B$ would cause at least $g_0$
distance failures. This proves the claim for every key. In particular every polynomial-group
column now rounds to its intended linear combination of the \emph{decoded} globals, since its
error is bounded by $L^{84}\mathcal E<\Delta/2$. More than $R+2F$ polynomial groups remain
good. The nonempty linear test polynomial has degree at most $R-1$. The product discrepancy
$A_1A_2-A_3-D_F H_0$ has degree at most $2F-2$ for $F\ge1$. Thus both vanish identically by
the unit Vandermonde property. Evaluating at the interpolation nodes recovers all products.
Decoding the original $V$ columns gives a solution to \eqref{eq:5}, with the stated global residual
tolerance. The distance groups justify the rounding on which the polynomial tests rely.

\subsection{One public challenge for all groups}\label{sec:3.3}

It remains to exclude acceptance with too many bad groups. The challenge
will encode a single string that the predictions on any sufficiently large set
of bad groups would recover. Let $J_c$ be the total number of groups. The bounds cover every layout in
Section~\ref{sec:5}.
\begin{equation*}
\begin{aligned}
 J_c&=(T_c+1)\sum_K M_K'+R+2F+g_0 < L^{38},\\
 a_j^{\mathrm{loc}}&\le 4\lambda\kappa < L^8,\qquad
 b_j^{\mathrm{loc}}\le 2\lambda < L^3,\\
 N_F&=\lambda\sum_j a_j^{\mathrm{loc}}< L^{48},\qquad
 N_{\mathrm{tab}}=2l\lambda\sum_j a_j^{\mathrm{loc}} b_j^{\mathrm{loc}}<L^{54}.
\end{aligned}
\end{equation*}
Indeed $\sum_K M_K'\le 2(\bar V+2^{56}g_0\kappa)<L^{36}$ and $T_c+1<L$. Here $N_F$ and
$N_{\mathrm{tab}}$ count mask and table columns across all copies, whereas $a_j^{\mathrm{loc}}$ and
$b_j^{\mathrm{loc}}$ count columns and equations in one copy. The challenge code uses
$g_0+J_c$ distinct points in $\mathbb K$, independently of the lifts in
Section~\ref{sec:3.2}. We denote the first $g_0$ points by $u_i$
and the others $v_j^*$. Within this check $c$ denotes a challenge rather than a committee
size. Encode a $g_0$-bit string $c$ by interpolating $D_c$ of degree below $g_0$ with
$D_c(u_i)=c_i$ in the field and taking the $\lambda$ binary coordinates of $D_c(v_j^*)$ for
group $j$, one bit per copy in basis order. The encoding uses no secret data.

A private program selects the first $g_0$ \emph{bad} groups in the first message, if they exist.
For each such group it reads the $\lambda$ predictions as the coordinates of a field element
$p_j^*$. It interpolates on these $g_0$ pairs $(v_j^*,p_j^*)$, evaluates at the $u_i$, and takes the
constant basis bit of each result as $p_i$. With too few bad groups it returns $p=0^{g_0}$. This
rule is total even when the predictions are inconsistent with every encoded binary string. If
all responses accept and there are at least $g_0$ bad groups, the selected predicted symbols
agree with the encoding of the actual challenge by Section~\ref{sec:3.1}. Consequently the
private program returns \emph{exactly that original binary challenge}.

We implement the program one output bit at a time as a layered binary branching program on the
secret bits of \eqref{eq:6}. A residual of $(a,y)$ starts at $y$ and subtracts $2^d a_i$ on a
one at bit $d$ of secret word $i$. The program scans coefficients and recomputes decoded
inputs for the local scalar equations. To check predictions it scans offsets in order,
recomputing each needed $b_h(\mu)$ and the target sum. It never stores a secret vector.
At one $u_i$ the Lagrange formula is
\begin{equation*}
 \sum_{j\in I}p_j^*\prod_{j'\in I\mathbin{\backslash}\{j\}}
          \frac{u_i-v_{j'}^*}{v_j^*-v_{j'}^*},
\end{equation*}
where $I$ is the selected set. Both loops enumerate $I$ by rescanning groups and counting
bad ones up to $g_0$. The inner scan starts afresh for each outer term. Public
coefficients, public column combinations, point inverses and field operations can be supplied
as public transitions. A constant number of $O(\log L)$-bit words, field registers and
counters suffice. In particular the secret-dependent set $I$ is never stored in the state. The
extension-ring expressions were expanded publicly into scalar equations. A private program
never stores a full element of $\mathcal R$, which could cost $\lambda l$ bits.

For an explicit conservative read bound let $a,b$ be maxima of local column and equation
counts. One bad-group test or one bit prediction takes at most $100D(a+1)^2(b+1)(l+1)$ secret
reads by the scans above (expand quadratics by ordered pairs). Per output bit at most
$10(J_c+1)^2(\lambda+1)$ such scans suffice including the preliminary count. The product is
below $L^{200}$. Unrolling by time and state, folding public steps into transitions and
padding shorter paths with ignored reads gives a polynomial-size uniform program. All public
preprocessing is polynomial time including computation of the coefficient rows in
Section~\ref{sec:3.2} and the deterministic construction in Appendix~\ref{sec:A}.

For bit $i$ the terminal for $b'\in\{0,1\}$ has label $b'G_{:,i}$. At a query of bit $j$ with
child labels $z_0,z_1$ the public label is
\begin{equation*}
                      z_0+B_j[z_1-z_0]\pmod Q . \tag{8}\label{eq:8}
\end{equation*}
The $g_0$ roots sum to $Z_0$. The half-turn in $c=[Z_0+(Q/2)e]$ prevents the challenge
from equaling the prediction in setting E. Both parties compute the challenge publicly
and \emph{encode} $c$ to determine all binary openings. They transmit neither the
expanded challenges nor a set of bad groups.

In E, projection by $(-s'^T,1)$ follows the true child at a cost of at most $g_0\eta$ in
lifted error per read by \eqref{eq:6}. Only one path contributes per root. The projection of
$Z_0-Gp$ has distance at most $g_0^2\eta L^{200}<Q/2$ from zero. If $c=p$, this projection is
$-Q/2\bmod Q$, a contradiction. Hence every accepted proof has fewer than $g_0$ bad groups.
Section~\ref{sec:3.2} now gives extraction for \emph{every} accepted proof on \emph{every}
supported E tape. The extractor reports failure on rejection. On acceptance it decodes
with the saved secrets, checks the claimed system and returns the requested fields.
Failure on inconsistent data makes it total outside E.

\subsection{Statistical witness indistinguishability under switched keys}\label{sec:3.4}

The columns that suffice for extraction are also part of the proof distribution we
must compare. Fix two satisfying assignments of the same layout. Assume agreement on all original
coordinates outside the switched keys, with the table key among the switched keys. The
quotient columns are on the table key, so the agreement extends to the other global columns.
All switched keys have uniform marginal distribution in the experiment where this lemma is
used. There are fixed-key quantities $\Theta_K$, independent of the layout, such that the
total variation distance of the two proof laws, for fixed public data, is at most
\begin{equation*}
 (2N_{\mathrm{tab}}+2\bar V)\sum_{K\ {\mathrm{switched}}}\Theta_K,\qquad
                  \mathbb E_{K\ {\mathrm{uniform}}}\Theta_K
                  \le 2^{-24g_0}. \tag{9}\label{eq:9}
\end{equation*}
The comparison includes the global columns. Fix the keys, assignments and auxiliary data
(even unswitched secrets) before drawing the fresh prover tapes. Only the expectation in
\eqref{eq:9} uses the initial uniform marginals, not a posterior given an adaptive history.
The deterministic public function yielding the initial $g_0$ bits may be arbitrary.

\paragraph{Tables.}
At both endpoints we replace the $N_{\mathrm{tab}}$ table columns by independent uniform
columns. The opening kernel draws a seed conditional on the column and required residue;
on an empty fiber it returns a fixed dummy. This kernel describes a law, not an algorithm. In the
original experiment the conditional procedure is exact because hidden table seeds affect the
challenge only through the columns. Given the masks and offsets, replacement costs at most
$N_{\mathrm{tab}}\delta_{K_*}$ per endpoint. This step is before any summation over
challenges.

\paragraph{A fixed string.}
We first compare replies to the encoding of a fixed $c$. The revealed mask residues on zeros and
shifted residues on ones are independent uniform, independently of the global seeds. On zeros
generate table values from these masks. On ones the selected entries per equation are uniform
subject to their sum being $-q(t)$, by translation of the offset fiber and $q(x)=0$. Thus all
revealed table values and the conditional opening kernels are common to the endpoints given
the revealed residues and uniform table columns.

Write $Y$ for all the revealed mask seeds. Its rows, each a vector of length $m$, have the form
\begin{equation*}
                      Y_s=u_s+\sum_i d_{si}r_i .
\end{equation*}
Here $d_{si}=0$ on zeros and the relevant public coefficients on ones. The sum is over the
integers. The law of $Y$ is independent of the assignment. Given $U,Y$ and the revealed
residues, reconstruct mask columns by commitment on zeros and by $E_{K(h)}(t_h;Y_s)-C_h(U)$ on
ones. This reconstruction remains a common map when a global column is replaced. In particular
the independent table columns and all other revealed data can be added by common kernels.

\paragraph{One seed in many sums.}
The same seed may occur in many revealed sums. As we replace the changed global columns
by independent uniform columns one at a time, $Y$ still uses the original seeds. For one
replacement we condition on all ordinary global seeds except $r_i$ and subtract their
contributions to $Y$. For one bit
$z$ of $r_i$ the side channel is a uniform box translated by the vector $(d_{si}z)_s$. Its two
conditional laws share common mass
\begin{equation*}
 \prod_s(1-d_{si}/W)\ \ge\
        1-N_F L^{84}/W\ \ge\ 3/4 .
\end{equation*}
Each coordinate of the seed sees independent mask randomness. Define $E(r)$ by revealing each
independent bit of $r$ with probability $1/4$ and erasing it otherwise, with erasures marked.
The side channel is a randomized function of $E(r_i)$ alone given the conditioned data. For
each coordinate take a common submeasure of mass $3/4$ on the overlap. On erasure draw from
its normalization, and on revelation draw from the normalized remaining measure for the
revealed bit. This proves the assertion simultaneously for \emph{any} allowed coefficients,
including key-dependent choices. In particular the distance for the replacement is bounded by
\begin{equation*}
 \gamma_K={\mathrm{TV}}\big((E(r),Kr),(E(r),U_{\mathrm{unif}})\big)
\end{equation*}
at the fixed key, by translation and data processing. Other unchanged columns are functions of
the conditioned seeds, and already replaced columns are generated independently. We can
therefore average out the conditioning after bounding each distance. Both endpoints lead
to the same joint law because the unreplaced messages agree. We never need a product
posterior across different global seeds.

\paragraph{Actual challenge.}
The first message itself determines which provisional reply counts. We restrict
the reconstructed measures to the event that the computed initial challenge equals
$c$. Restricting both measures to the same event cannot increase the sum of
absolute differences divided by two. The results are subprobability measures, not
conditional laws. Their sum recovers the actual experiments exactly, without dividing
by the probability of any pattern. There are $2^{g_0}$ terms although the verifier
checks $\lambda J_c$ binary answers. Thus we may take
\begin{equation*}
             \Theta_K=\delta_K+2^{g_0}\gamma_K .
\end{equation*}
For $E(r)$ the expected posterior collision probability is $(1/4+3/8)^m=(5/8)^m\le 2^{-m/2}$.
By \eqref{eq:4} the mean of $\Theta_K$ is at most
$(2^{(g_0-m)/2}+2^{g_0+(g_0-m/2)/2})/2\le 2^{-24g_0}$.
This proves \eqref{eq:9}. At matching classical histories we can couple replies to
adaptive classical requests given the keys. Quantum secret calls require the channel
argument of Section~\ref{sec:7.1}. In both cases we sum the fixed-key bounds over all
eligible keys and the call budget before averaging over the initial keys. There is no
conditioning on a favorable public key or a future transcript.

\section{Authorization by private projection}\label{sec:4}

Witness indistinguishability compares two satisfying assignments. Where does the
second one come from? We adapt the private projection of Qian Peng and Peiwei Wu's
setup-free CCA2 construction~\cite{projection}. The identity in \eqref{eq:10} lets
us authorize an alternative assignment without proving a signature circuit.

Each registration uses independent coins except for the dependencies specified below.
Three independent uniform binary-input hash matrices over $\mathbb Z_Q$ have height
$8\chi n$ and widths $2h$, $2+2h$ and $17h$. Reading the $h$ bits of each product
defines $H,H_N,H_R$. Padding a public record with a one followed by the fewest
possible zeros gives complete blocks of $h-1$ bits. Starting from $0^h$, each application of $H$ reads
the current digest, a bit indicating the first block, and the block itself, in that
order. We denote the result by $H^*$. For distinct records with equal digest, tracing
equal inputs backwards must expose different inputs with equal output: otherwise
the flags force simultaneous termination and the padding forces equal records.

A label consists of $2h$ images under $H$ of independent $2h$-bit strings indexed by position
and bit. A signature on an $h$-bit digest discloses the corresponding $h$ strings. Verification
checks the full ordered list. An honest sender makes a fresh such label $V_{\mathrm{body}}$,
includes it in the tagged record with registration, key, $X$, the public tag and \emph{all}
arithmetic proof data, then signs $H^*$ of that record. The ciphertext transmits $X$, label,
tag, proof and signature once. Fixed key and registration data are supplied locally when
verifying.

Key generation publishes an independent uniform $h$-bit root $\rho$. A path to a body label
contains a $16h$-bit salt, a top digest and $J$ records consisting of a direction bit and two
$h$-bit child digests. A valid path satisfies $H_R({\mathrm{salt}}\Vert{\mathrm{top}})=\rho$.
Starting at the top, the path check compares the current digest with
$H_N(00\Vert{\mathrm{left}}\Vert{\mathrm{right}})$ at each record before following the
indicated child. The final digest must equal $H_N(01\Vert H^*(V_{\mathrm{body}})\Vert 0^h)$.
The digest $H_N(10\Vert 0^{2h})$ is reserved for empty subtrees. Thus
\begin{equation*}
                  b_T=17h+J(1+2h)\le L^{11}.
\end{equation*}
The redundant digests allow checking one hidden hash input at a time without storing a whole
hidden digest. A real sender generates no path.

The initializer samples a uniform private $\theta\in\mathbb Z_Q^n$. A public tag is a matrix $T$ of $b_T$ rows
of length $n$ and a response vector $y$. Real senders choose both independently uniform. For a
private enable bit $d_e$ and the bits of $\theta$, define the predicate $f$ to be zero just
when $d_e=1$ and rounding $y-T\theta$ at centers $0,Q/2$ gives a verifying path to the body
label. The rounding tie convention is unchanged. Real generation uses $d_e=0$. All
modes run the \emph{same program} with the enable bit as private input.

For each bit $\xi_i$ of $(d_e,\theta)$ publish, using the main table key $K_*$,
\begin{equation*}
                 Y_i=K_* R_i+\xi_i G ,
\end{equation*}
where each $R_i$ is independently uniform binary of shape $m\times g_0$. In the public program
for $f$ give terminal bit $b'$ label $b'\Delta e$ and use \eqref{eq:8} with $Y_i$ in place of
$B_i$. Call the root $Y$. The private computation starts with vector zero at a terminal. At a
node use
\begin{equation*}
 r_{\mathrm{node}}=r_{\xi_i}+R_i[z_1-z_0]\quad\text{over the integers}.
\end{equation*}
By induction, with $r_T$ the root vector,
\begin{equation*}
       Y=K_*r_T+f\Delta e\bmod Q,\qquad 0\le (r_T)_j<L^{80}. \tag{10}\label{eq:10}
\end{equation*}
For the bound, a hidden path-bit read costs a $D$-bit residual computation. To check
an output bit of $H_R,H_N$ the program scans the indicated record for its output row
and compares with the top, the selected digest in the preceding record, or a public bit
for the root or leaf. The leaf expression is public. Recomputing the direction as needed
leaves only counters, a constant number of residue words and flags to store. Counting the levels,
positions, output bits, and at most $b_T$ hidden reads per scan gives a conservative
$100(b_T+1)^5(D+1)<L^{70}$ secret reads including the enable bit. Unroll as in
Section~\ref{sec:3.3}. Each selected step adds at most $g_0$ per entry. Public evaluation uses
neither a path nor $r_T$.

The authorization bit $z$, its complement $a=1-z$ and the binary expansion of a
vector $v_T\in[0,L^{80}-1]^m$ enter the layout with the constraint
\begin{equation*}
                       K_*v_T=zY\bmod Q . \tag{11}\label{eq:11}
\end{equation*}
When $f=1$ and $z=1$, subtracting \eqref{eq:10} from \eqref{eq:11} would give
$K_*(v_T-r_T)=\Delta e$ modulo $Q$. Its projection has distance at most $2m L^{80}\eta<\Delta$
on the left and exactly $\Delta$ on the right. This excludes $z=1$ for every supported genuine
$K_*$. When $f=0$, the proof generator holding the private data can take $z=1,v_T=r_T$.
Ordinary encryption always takes $z=0,v_T=0$. No party proves knowledge of a path or a
signature. The equations in \eqref{eq:11} are part of \eqref{eq:5} by the direct digit
procedure below.

\section{Keys, equations and algorithms}\label{sec:5}

Each row contains several slots but the server keeps the secret for only one.
The main proof binds all of them to the same share on a real key. A second,
distinct task remains for the server: to certify its decoded row without naming
the slot it read.

\subsection{Selector and setup}\label{sec:5.1}

Let $\mathbb F$ be a field of order $2^\nu$, with $\nu=\lceil\log(c+1)\rceil$. We represent
its elements by binary polynomials modulo the first monic irreducible of that degree,
ordered by coefficients. Existence follows by the argument of Section~\ref{sec:3.2}.
Exhaustive trial division by monic polynomials up to half the degree finds one in time
polynomial in $c$. The first $c$ nonzero encodings serve as evaluation points $\alpha_i$. Addition is XOR and
multiplication by a fixed field element is binary linear.

The initializer samples the coefficients of the selector
\begin{equation*}
      S(T)=s_0+\sum_{j=1}^{t-1}s_j T^j,\qquad
      s_0\gets\{0,1\},\quad s_j\gets\mathbb F
\end{equation*}
independently and uniformly on the indicated sets. The main auxiliary and table key
$K_*$ and the share proof key $K_S$ are independent genuine keys. Each slot
$(i,x')\in[c]\times\mathbb F$ has an independent \emph{certified} variant of a genuine key.
Its top $n$ rows have the form
\begin{equation*}
              A'=[U\mid G_n-UZ],\qquad
    G_n=I_n\otimes(1,2,\ldots,2^{w-1}),
\end{equation*}
where $U$ is uniform of width $m-D$ and $Z$ consists of $D$ independent binary columns of
length $m-D$. The initializer generates the response row as usual with a fresh uniform
secret and bounded errors, then erases $Z$.

Two fitting secrets differ by a vector $v$ for which the entries of $v^TA'$ are at circular
distance at most $2\eta$ from zero. Multiplying by $(Z;I_D)$ vertically concatenated gives
$v^TG_n$ with distance at most $2\eta(m-D+1)<Q/2$. For a nonzero coordinate the power of two
at position $w-1$ minus its 2-adic valuation would give exactly $Q/2$, impossible. Thus the
fitting secret is unique. The top matrix is within
\begin{equation*}
             D\,2^{(D-(m-D))/2}/2 \le D\,2^{-24g_0}
\end{equation*}
of uniform by \eqref{eq:4} with output length $D$, conditioning on $U$ and coupling the $D$
independent columns. Generating the secret and responses subsequently preserves the bound,
including the secret. All projection and extraction arguments use only the stated bounded
errors.

One array \eqref{eq:6} covers the main and all slot keys; a separate array covers only
$K_S$. The initializer generates the authorization data of Section~\ref{sec:4} with $K_*$
and publishes the public data, dimensions and identifier. Server $i$ receives only its
index, $S(\alpha_i)$, the corresponding slot secret and public data. In extraction mode
the initializer also saves all main and slot secrets separately. It erases every other
private value. The independent selectors need no public commitments. With a single
receiver and one server there is one fair selector and exactly two slots.

\subsection{Direct linear layouts}\label{sec:5.2}

In the layouts for \eqref{eq:5} each variable is binary and has its idempotence equation.
We encode an unsigned integer in $j$ low-first bits for $[0,2^j-1]$. The two signed
encodings differ even at zero. For a difference of unsigned lists the honest encoding
uses the positive and negative parts, so zero is $(0,0)$; extraction need not recover unique parts. For a value
$v\in[-b_s,b_s]$ use $(u_+,u_-)=(b_s+v,b_s-v)$ with $\lceil\log(2b_s+1)\rceil$ bits
each. Here zero is $(b_s,b_s)$, two empty lists if $b_s=0$. Substitute $u_+-b_s$ for
the value and enforce $u_++u_-=2b_s$ exactly. In \eqref{eq:15} use a separate row of
\eqref{eq:12} modulo \emph{$Q$} for this last equality. Indeed $b_s\le L^{232}$, so even the
sum of two maximal lists is below $Q$. A single equality modulo $P$ would be insufficient for
the long lists.

\paragraph{Large-modulus linear rows.}
In a congruence modulo $Q$ we expand signed variables, move all summands to the left
and reduce each coefficient to $[0,Q-1]$. A constant term multiplies a fixed public one,
not a bit chosen by the prover. For coefficient digits $c_{ij}$ at position $j$ require
\begin{equation*}
               C_j+\sum_i c_{ij} b_i=2C_{j+1}
               \quad(0\le j<w),\qquad C_0=0 . \tag{12}\label{eq:12}
\end{equation*}
Each carry has $16k$ unsigned bits. The last carry $C_w$ may be nonzero: weighting the
rows by $2^j$ leaves $Q C_w$ on the right after cancellation.
There are fewer than $L^{12}$ input bits per such row. Thus the indicated equalities in
$\mathbb Z_P$ are exact in the integers. Telescoping gives the congruence. Conversely
divisibility by $2^w$ makes each low-column sum even in order and induction bounds every carry
by the number of inputs. For both \eqref{eq:11} and the share rows below, this costs
$O(wk)$ additional bits per row irrespective of its density.

\paragraph{Short vector.}
Let $X_j$ be the unsigned $4k+2$ bits of the shifted coordinate, and write $x'_j=X_j-L^4a$.
For each application row impose
\begin{equation*}
             \sum_j A_{ij}x'_j-u_i a=q(z_i^+-z_i^-)
\end{equation*}
on canonical unsigned entries with $12k$ bits per quotient part. For every coordinate
we introduce all pair products of its bits as binary variables with product equations.
Their weighted sum represents $X_j^2$, so the norm constraint takes one linear row:
\begin{equation*}
 \sum_j\big(X_j^2-2L^4X_j+L^8a\big)+s_{\mathrm{slack}}=\beta^2 a \tag{13}\label{eq:13}
\end{equation*}
with $8k+1$ unsigned slack bits. At $a=1$ this is precisely the squared norm test. At $a=0$
all primary fields may be zero. For the infinity norm replace \eqref{eq:13} and its products
by two unsigned $4k+2$ bit slacks per coordinate equaling $\beta a\pm x'_j$. With $a=1$ honest
quotients fit because $d\le L^2$, $q,\beta\le L^4$. Even for arbitrary bit settings the row
differences and \eqref{eq:13} have magnitude less than $L^{20}<P$, by bounding each weighted
sum by its all-ones value. Hence no modular slack is introduced.

\paragraph{Threshold shares.}
Embedding the $b$ bits of the concatenated $X_j$ individually in $\mathbb F^b$ gives
$m_x$. The vector polynomial $P_x(T)$ has degree below $t$, these bits as constant and
$\nu$ bits per coordinate per higher coefficient. Auxiliary bits $e_{i,\ell}$ give the
binary encoding of $P_x(\alpha_i)$, with $1\le\ell\le b\nu$ indexing the row bits in
coordinate and then basis order. Each such bit is the XOR of a
fixed subset of the coefficient bits, by the field representation. Require the corresponding
integer sum minus $e_{i,\ell}$ to be twice a $12k$-bit unsigned quotient. These equalities fit
strictly inside $P$. Finally, for each slot bit $v_{i,x',\ell}$ impose
\begin{equation*}
                       a\,v_{i,x',\ell}=e_{i,\ell}. \tag{14}\label{eq:14}
\end{equation*}
All variables except $v_{i,x',\ell}$ use $K_*$. These slot variables use their respective slot
keys. With $a=0$ one may set the entire polynomial and all primary auxiliary data to zero
independently of the actual bit strings in the slots.

All equations are in fixed order by the displayed groups, row, coordinate and bit, using the
same public expansion at the verifier. The identity $a+z=1$ and \eqref{eq:11} are always
included. There is no multiplication of two long secret integers in the public check. Products
in \eqref{eq:13} and \eqref{eq:14} have exactly the form in \eqref{eq:5}.

\subsection{Encryption, verification and full decryption}\label{sec:5.3}

After checking $X$ and the witness, the sender generates the tag and body label of
Section~\ref{sec:4}. It uses ordinary authorization values and fresh uniform nonconstant
coefficients of $P_x$. Every slot in row $i$ receives the same encoding of
$P_x(\alpha_i)$. The sender fills the integer equations as specified, proves
\eqref{eq:5} as in Section~\ref{sec:3} and signs as in Section~\ref{sec:4}.
The slot columns $U$ of this proof \emph{are} the ciphertext table. There is no
second encryption and no separate claim about opening its randomness.

Public verification checks the syntax, instance bounds and body signature. It recomputes $Y$,
the required layout and public challenge, then checks all responses. Secret operations reject
on failure. For a verified ciphertext the row decoder reads the slot columns at the
server's retained index, requires binary results within the residual tolerance of
Section~\ref{sec:5.4} and parses a field vector. Full \textsf{Dec} decodes each specified server and interpolates the vectors at
zero. For values $y_j$ at distinct points $\alpha_j$, the interpolation is
\begin{equation*}
                \sum_{j} y_j\prod_{i\ne j}
                         \frac{T-\alpha_i}{\alpha_j-\alpha_i}.
\end{equation*}
It has the prescribed values and is unique since a nonzero polynomial of degree below $t$ has
fewer than $t$ roots. At zero the result must be a bit embedding and the parsed witness
must satisfy the original relation, or decryption fails. These checks also define
\textsf{Dec} in the comparison games.

\subsection{Public verification of shares}\label{sec:5.4}

Deterministic row recovery runs verification and the row decoder of Section~\ref{sec:5.3} with
the tolerance below. If decoding fails, \textsf{Share} returns failure. Otherwise it
uses the coins of Section~\ref{sec:1.2} to return the index, row vector $y$ and a fresh
proof as in Section~\ref{sec:3} with all variables and tables under $K_S$. Each slot has
a one-hot indicator $d_{x'}$ (their integer sum is one) and an $n$-word vector $s_{x'}$
with $w$ bits per word. For each key column $(u',v')$ of that slot and each of its encrypted
bit columns $(u'',v'')$ impose, respectively,
\begin{equation*}
 \begin{aligned}
    d_{x'}v'-s_{x'}^T u'&=e' \bmod Q, & |e'|&\le\eta,\\
    d_{x'}(v''-\Delta[y]_\ell)-s_{x'}^T u''&=e''\bmod Q,
                                         & |e''|&\le \mathcal E .
 \end{aligned} \tag{15}\label{eq:15}
\end{equation*}
Here $[y]_\ell$ is the public row bit corresponding to column $(u'',v'')$. The layout uses
the interval encoding and \eqref{eq:12}. A nonselected slot has zero vector and residuals,
with $(\eta,\eta)$ and $(\mathcal E,\mathcal E)$ as the respective slack pairs.
After rounding, the decoder fails unless the residual of each selected ciphertext column
lies within $\mathcal E$ of its claimed bit center. Both \textsf{Dec} and the reference
operations enforce this same check. Thus a proof witness is available even for accepted
but malformed ciphertexts at intermediate keys. The selected key secret always fits. Honest
columns and all accepted real columns pass this test as shown next.

\textsf{ShareVerify} verifies the ciphertext and checks the row proof against the actual
slot data and proposed $y$. \textsf{Combine} discards invalid responses and takes the
first accepted response per index. It interpolates on the $t$ smallest remaining indices
and performs the same final checks, failing if too few indices remain. The servers can
all respond in one round.

Since $\mathcal E\le L^{232}$, each unsigned error slack has width at most $234k$. All
large-modulus rows have at most $80km+2nw+2000k+10<L^{12}$ input bits, including errors. Carry
counts are at most $16kw$ per row. Main terms are at most $d(4k+2)^2$ square-expansion
products, $c|\mathbb F|b\nu$ slot bits,
$cb\nu$ evaluation bits, $O(tb\nu)$ coefficient bits and $O(rk+cb\nu k+mk+nwk)$ other bits. In
a share there are $|\mathbb F|(m+b\nu)$ rows of type \eqref{eq:15}, each with its own additional
interval row and $O(wk)$ carry and error bits overall plus $|\mathbb F|nw$ secret bits in total. Using
$|\mathbb F|\le 2(c+1)$, $\nu\le 3k$, \eqref{eq:2} and the displayed widths gives $V,F,R<L^{32}$ for
each layout. In particular the activation and carry checks are well below $P$.

\subsection{Exact soundness, extraction and quorum agreement}\label{sec:5.5}

For every accepting ciphertext in a real registration, Section~\ref{sec:3.3} gives
one globally consistent decoded satisfying assignment. This does not require the public
instance to have a unique witness or the auxiliary slacks to have unique representations.
Equations \eqref{eq:10} through~\eqref{eq:12} force $a=1$ because the enable bit is zero.
Idempotence, the integer bounds, the norm constraints and the congruences give an exact
short vector. The extractor reads this vector from the decoded auxiliary columns;
the public verifier returns only its decision.
Equation~\eqref{eq:14} fixes every slot of a row to the same share. The distance groups
bound the residual error of each $U$ by $\mathcal E$, so the row tolerance test succeeds.

For any accepted share, extraction in \eqref{eq:15} supplies an index with a fitting key. Its
secret equals the registered one by certification. Since $\mathcal E<\Delta/2$, its asserted
bits agree with the unique decoded row. Interpolation gives the same witness for every
accepted quorum even if some responses were supplied maliciously. Honest encryption and honest
responses pass every possible challenge by Section~\ref{sec:3.1}. None of these implications
conditions on a likely setup event or on computational hardness.

\section{Issuance, classification and decision filters}\label{sec:6}

In the privacy proof the challenger needs an authorized assignment for each
issued ciphertext. Its path must remain private, yet the reduction must be able to
classify any other eligible ciphertext that admits such a path. We first describe
how the challenger reserves the paths before it knows the order of requests.

For the global cap of $C$ successful challenges the privacy proof reserves $C$ independent
body labels and signing tapes at each registration. This local preallocation totals $NC$
labels, of which at most $C$ are issued. Their leaf digests occupy the first $C$ leaves in
binary order in a tree of depth $J$. Every maximal subtree containing no allocated leaf
gets the reserved empty digest. The internal rule determines all ancestor digests, giving
$\rho=H_R({\mathrm{salt}}\Vert{\mathrm{top}})$ with an independent uniform salt. This requires
$O(1+CJ)$ nodes per receiver. The budget belongs to the reduction alone. Fix the preallocated
signing tapes, tree and top, but not the salt or $H_R$. By \eqref{eq:4} on the salt
columns, replacing an independent uniform root by this root costs at most
$2^{(h-16h)/2}/2\le2^{-24g_0}$ in average distance, including the public hashes in the
joint law. At this comparison the salt has no other use.
Each successful challenge consumes the next label at the chosen receiver. Its path stays
private. Each allocation signs at most once. The top is independent of $H_R$ before forming
the root. All public hash matrices are independent of the other setup coins.

For a challenge with path $\pi$ the new tag law is
\begin{equation*}
           T\text{ uniform},\qquad
           y=T\theta+\epsilon+(Q/2)\pi \pmod Q \tag{16}\label{eq:16}
\end{equation*}
using independent decision-law errors. Thus $f=0$ at enable one. The signed body still
includes this whole tag and the actual proof. A label signs at most one record \emph{per
generation occurrence}, even if two labels accidentally have equal images.

Fix a classical issuance prefix at the stage with enable one, issued challenges, genuine main
and slot keys and main check in E. Call a basis address \emph{exceptional} if eligible for a
secret operation, publicly verified, and $f=0$. Eligibility includes all syntax and log checks
before secret decoding. The following deterministic classification also applies to fresh
verified extraction submissions with $f=0$. All ties use the first index in the fixed public
order. A reduction knows the tree, signing tapes, issued records and $\theta$ at this stage.

\begin{enumerate}
\item If the body label has already been issued \emph{at this receiver}, its first occurrence is the comparison point. Either the record or the signature differs, since equality of both would reproduce the exact logged pair. A changed signature on the same record gives distinct openings with identical hash. On different records with equal digest we trace $H^*$ backwards. For distinct digests the first changed position requires an unused opening at that occurrence.
\item If the receiver has allocated the label but never issued it, the classifier selects the first required opening of its first allocation, again unused. In both unused-opening cases the comparison with the stored string comes \emph{after} selection. Unequal strings give a collision in $H$; equality gives an exact guess.
\item Otherwise the classifier reads the path with the locally known $\theta$. A root input different from the reserved one gives a collision in $H_R$. For equal inputs the classifier follows the supplied directions and compares each internal hash input with the reserved tree. The first difference or entry into an empty subtree gives a collision in $H_N$, including at an empty leaf. At an allocated leaf the label differs, so either the leaf inputs differ with equal $H_N$ output or $H^*$ agrees on distinct labels. The latter gives a collision in $H$.
\end{enumerate}

Write $\mathcal G$ for the exact-guess addresses and $\mathcal E_{\mathrm{col}}$ for the other
exceptional addresses. On the latter the classifier gives a specific receiver, hash and
nonzero difference $v$ of two binary inputs with identical hash. It uses only classical data
and the query address. It can be computed, used as a control and erased. This classification
does not mark any event in the adversary's history.

\subsection{The unused-string estimate}\label{sec:6.1}

The estimate requires that answers and state transitions depend on each unused raw
signing string only through its image. In particular, an answer may depend on
exceptionality without consulting the split into guesses and collisions. Just before any one
call, the expected squared norm on $\mathcal G$ is at most
\begin{equation*}
             R_{\mathrm{sign}}2^{-h},\qquad R_{\mathrm{sign}}=2hNC . \tag{17}\label{eq:17}
\end{equation*}
The count $R_{\mathrm{sign}}$ includes all $2h$ openings at each of the $NC$ locally reserved
labels, even when an allocation is never issued. Squared norm means the probability of the
corresponding basis event if measured, with classical histories weighted by their
probabilities. The reduction does not perform this measurement.

Fix one allocated opening, all matrices and other independent classical coins. Write
$x\in\{0,1\}^{2h}$ for this raw string. We track the subnormalized branches up to, but
not including, the first direct use of the string on each branch. The surviving state for each possible
image $y$ depends on $x$ only via $y$. Indeed, the tree, the decision whether to sign with
this string and the choice of a proposed missing opening before the final equality test have
precisely this property. Even if another allocation happens to have the same image, its
independent coins have been fixed. For a fixed $y$ the total mass of proposals for this
position, summed over all proposed strings, is at most one. Thus the mass summed over $x$ such
that $H(x)=y$ of the proposal equal to $x$ is at most one. Averaging over $2^{2h}$ strings
and summing over at most $2^h$ images gives the bound per position. Summing over positions
proves \eqref{eq:17}. This proof applies to arbitrary
quantum side registers. It also gives \eqref{eq:17} for \emph{one} stopped classical proposal
over a list of submissions if the process stops at the first exceptional submission, since the
disjoint stopping branches have total mass at most one. No factor for list length is necessary
there.

\subsection{A response test for an entire set of addresses}\label{sec:6.2}

The filter must work without identifying a single query to inspect. In the oracle
comparisons \emph{all} public hashes come from disjoint blocks of the top coordinates
of the decision input. For each receiver, each of the three matrices of width
$a'\in\{2h,2+2h,17h\}$ stacks $8\chi$ blocks of height $n$, with one sample per column per
block. Write $b_i$ for the vector of private responses to block $i$ of the selected matrix.
The whole collection of responses is one table $R$. These hash comparisons use the original
responses directly, with no shifts or additional secrets. For an address in
$\mathcal E_{\mathrm{col}}$ define
\begin{equation*}
 \begin{aligned}
 I&=[-2^{w-128k-1},\,2^{w-128k-1})\pmod Q,\\
 G_R(d)&=\prod_{i=1}^{8\chi}\mathbf{1}\{v^T b_i\bmod Q\in I\},\\
 \rho_f&=2^{-1024k\chi},\qquad \alpha=\sqrt{\rho_f}=2^{-512k\chi}.
 \end{aligned} \tag{18}\label{eq:18}
\end{equation*}
Off the classified collision set $G_R=0$. The classical prefix is implicit.

\begin{itemize}
\item On a genuine decision input $G_R=1$ \emph{simultaneously} for every classified collision at every prefix. The public matrix kills $v$ in every block. The remaining integer error has magnitude at most $17h\eta < 2^{w-128k-1}$ by Section~\ref{sec:2}. One common LWE secret suffices.
\item Conditional on the public tops, a uniform decision table consists of independent uniform words. For any \emph{fixed} prefix and chosen collision, its probability of passing is $\rho_f$. Indeed $v$ has a coordinate $\pm1$. Each scalar in \eqref{eq:18} is uniform and the blocks are disjoint. Different addresses can have arbitrarily correlated tests. We never assume this marginal for a query chosen after observing a table-dependent oracle.
\end{itemize}

\paragraph{Normalized preparation.}
For a fixed classified collision, let $\mathcal T$ be the set of all possible tables. There is
an exact reversible preparation of
\begin{equation*}
             (\rho_f|\mathcal T|)^{-1/2}
                      \sum_{R:G_R(d)=1}|R\rangle .
\end{equation*}
In each selected block all words are free except the first coordinate with $v_j=\pm1$.
Translating a uniform bit string into $I$ gives a uniform target dot product: the string
is a $(w-128k)$-bit word. The target determines the omitted coordinate since $v_j^{-1}=v_j$.
Unselected blocks are free. This parametrizes the passing tables bijectively by a fixed
number of fair bits. Hadamards and reversible arithmetic implement the parametrization;
its inverse clears the parameter register. A superposition of prefixes and addresses can
control the preparation, with no copy of a collision
left over. Equivalently its amplitude at a table is
$\mathbf{1}_{G_R(d)=1}/(\alpha\sqrt{|\mathcal T|})$. A usual uniform preparation has amplitude
$1/\sqrt{|\mathcal T|}$. Controlled Hadamards may be taken as exact gates, or obtained by
conjugating controlled $Z$ by rotations about $Y$ through $\pm\pi/4$ on the target.

\section{Adaptive privacy reduction}\label{sec:7}

To compare a real side $d_{\mathrm{LR}}=b'$ with its reference experiment $Z_{b'}$,
we change the challenge columns before changing the answers. Until the latter change,
\textsf{Share} and \textsf{Dec} use the actual selected secrets. Disclosures use those
secrets throughout and never expose the registration's extraction data.

We can dispense with certification at the cost of the estimate in Section~\ref{sec:5.1}
per slot, replacing certified tops by uniform tops with genuine responses. Uniqueness
was needed for malicious-share soundness. Here agreement suffices: the oracle and the
prediction use the same generated fitting secret for each slot. Private preallocation
preserves the law of the challenge labels. Replacing the independent uniform roots by
the prepared roots of Section~\ref{sec:6} costs at most $N2^{-24g_0}$. The tags are
still uniform and public algorithms use only the roots, so the private salts are not used yet.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}cYl@{}}
\toprule
Test & Operation in order & Signed change \\
\midrule
1 & Make both arrays \eqref{eq:6} uniform for every receiver & $+g(D_{1,b'})$ \\
2 & Make $K_*,K_S$ and every unretained slot uniform & $+g(D_{2,b'})$ \\
3 & After randomizing the public projection matrices, issue tags by \eqref{eq:16} & $-g(D_{3,b'})$ \\
4 & After installing the enabled projection and changing the proof witnesses, restore $K_*$ and unretained slots to genuine & $-g(D_{4,b'})$ \\
5 & Restore just the main evaluation matrices \eqref{eq:6} to E & $-g(D_{5,b'})$ \\
\midrule
6 & Apply the first collision filter, \eqref{eq:Q2} & $+g(D_{6,b'})$ \\
7 & Pack the remaining filter changes, \eqref{eq:Q5} & $+g(D_{7,b'})$ \\
\bottomrule
\end{tabularx}
\end{center}

Each sign refers to the output-one probability before the change minus that after it.
The seven rows do not all read the same bit. Tests 1 through 6 return the adversary's
output. Test 7 returns the randomized interference readout of Section~\ref{sec:7.2},
including sign correction and constant padding.

\paragraph{Comparisons 1 and 2: which secrets are needed?}
Test 1 generates all bases locally, using their known secret bits for offsets on the independent
decision blocks of Section~\ref{sec:3.1}. Conditional on all selector polynomials, Test 2
installs independent shifted blocks at the indicated keys. With the enable bit still zero,
the known $\theta,R_i$ suffice to generate the projection from the actual $K_*$. All challenge witnesses are
ordinary assignments of the public equations, even when a key is uniform. Public verification
never needs a hidden prediction. The retained keys suffice for every secret operation, since
\eqref{eq:15} has a witness whenever the algorithm elects to prove. No comparison obtains the
unknown secret of a switched block.

\paragraph{Comparison 3: changing the tags.}
With $K_*$ uniform we can replace the projection matrices by independent uniform matrices. Before
this change $R_i$ are unused except in those matrices. Given $K_*$ and the private bit string
the cost is bounded by $(D+1)g_0\delta_{K_*}$ per registration. With these matrices uniform
there is no other use for $\theta$. Test 3 translates fresh decision responses by the chosen path
times $Q/2$, using one shift per receiver across all its calls. Uniform responses give the old
tag law. Genuine responses give \eqref{eq:16} with a uniform hidden secret. Neither public
proofs nor answers need to know it. The path is computed with local tree data before the
response is used. The signed change has the reverse orientation shown in the table.

In the resulting law we can generate $\theta$ locally for all tags at that receiver.
Installing fresh $R_i$ and the projection for this same secret with enable one incurs
the same statistical cost. The private $R_i$ now remain available. This is a comparison of
distributions of freshly initialized experiments. It does not require recovering any challenge
secret. The projection switch before changing assignments is valid because the ordinary
witness always uses $z=0,v_T=0$ and does not consult $R_i$.

\paragraph{Changing the challenge assignments.}
For each valid challenge let $m_0,m_1$ be the two embedded vectors, $\delta=m_1-m_0$, and let
$P_{b'}$ be the original fresh polynomial of constant $m_{b'}$. The alternative witness uses
$z=1,a=0$, the short $r_T$ from \eqref{eq:10}, its carries and zero primary auxiliary data.
Its actual slot strings encode
\begin{equation*}
                   P_{b'}(\alpha_i)+(x'-S(\alpha_i))\delta \tag{19}\label{eq:19}
\end{equation*}
at slot $(i,x')$. Equation \eqref{eq:11} holds by the issued path and \eqref{eq:14} holds
because all $e_{i,\ell}=0$. Both assignments satisfy the same system. The retained-slot
values are exactly unchanged. Every variable that changes uses a uniform key. This includes
the new quotient coefficients, which use the uniform table key. Thus \eqref{eq:9} covers
\emph{all} transmitted columns, masks, tables and answers. On agreement, signing is common
postprocessing. Since the encrypted slots are themselves proof columns, no separate
simulation theorem for an encryption-seed proof is needed. The proof-generation coins
are never subsequently disclosed.

\paragraph{Comparisons 4 and 5: restoring the main check.}
Test 4 restores the main and unused keys from disjoint blocks. It generates the projection
from the current main key with locally known binary matrices and a known enabled secret.
The authorized witness uses \eqref{eq:10} and needs no unknown decryption key. Test 5 can
generate all main and slot secrets locally in public order, independently of the selectors.
The offsets in \eqref{eq:6} are then known. The share key $K_S$ and its evaluation matrices
remain uniform for the rest of the argument.

These five tests are quantum algorithms using classical decision samples. Each can answer a
superposition over \emph{all} legal and illegal requests, since every required retained secret
is local and all exclusions are public given the log. For the statistical change of challenge
assignment the request is classical. Fix setup and condition on a common classical history,
keeping the adversary's conditional quantum state. Fresh proof coins are independent of that
state. Couple the classical replies by matching their common probability mass. The two
continuations on a matched reply have the same state, since unused challenge proof coins are
subsequently discarded. Alternatively replace one reply at a time, bounding the change by its
total variation at that prefix. The fixed-key estimate \eqref{eq:9} bounds every choice of
request. Sum over eligible keys before averaging over the setup. An identical argument applies
to the initial statistical changes by sampling the compared classical data jointly.

\subsection{Changing the Share witness and treating exact guesses}\label{sec:7.1}

We can now ask what changes when a server reads slot zero instead of the slot it
retained. In Sections~\ref{sec:7.1} and~\ref{sec:7.2} the symbols $U,V,W$ denote operations rather than
arithmetic parameters. Let $U$ denote the retained operation at a prefix and $V$ the reference
operation using slot $0\in\mathbb F$ in \emph{each} row. The syntax, verification,
eligibility, failure and disclosure rules agree. We fix the fresh tape when viewing the operations as
unitaries. For a nonexceptional eligible verified input, \eqref{eq:10} through~\eqref{eq:12} and main
extraction force $a=1$. The residual bounds and \eqref{eq:14} give identical row outputs for
every slot and hence identical \textsf{Dec} outputs. For \textsf{Share}, \eqref{eq:15} has two
satisfying assignments for the same statement and row. All its variables have uniform key
$K_S$ at this stage. Define $W$ by using $U$ on exceptional inputs and $V$ elsewhere. We first
compare $U$ with $W$.

We need a bound that allows the rest of the interaction to depend on the reply.
For unit vectors $\psi,\phi$ and any final acceptance effect $0\le E\le 1$ we have
$|\langle\psi|E|\psi\rangle-\langle\phi|E|\phi\rangle|\le2\|\psi-\phi\|$,
by expanding the difference and Cauchy--Schwarz. This includes arbitrary common continuation,
as its final acceptance probability is an effect on the current state. One may equivalently
purify all measurements by storing orthogonal outcome records, keeping discarded registers
untouched. For two XOR operations differing only on addresses in a set $S$, their vector
difference on a purified input $\sum_d |d\rangle|\xi_d\rangle$ has squared norm at most
$4\sum_{d\in S}\|\xi_d\|^2$, by orthogonality of the unchanged addresses. A single-call change
with expected mismatch weight at most $p$ therefore costs at most $4\sqrt p$ on output
probabilities, by Cauchy--Schwarz. It suffices to bound the weight in the common prefix state
of a one-call hybrid.

For a fixed classical history, the input density operator has blocks
$|d\rangle\langle d'|\otimes X_{dd'}$. The averaged output block uses just the joint law of
the two answer strings, acting by left and right XOR. For $d=d'$ this is the same draw twice.
For distinct \textsf{Share} addresses Section~\ref{sec:1.2} gives independent proof tapes.
Controlled uses of a single address use its same draw. Thus one can analyze each endpoint
using a full independent table of \textsf{Share} draws for this call. We couple the two
tables independently by address, always matching the exceptional replies and matching all possible
common mass elsewhere. These possibly exponential tables are \emph{only} for estimating the
channels. Every actual decision test uses the efficient shared tape of Section~\ref{sec:1.2}.

By \eqref{eq:9} the mismatch probability at any address is at most
$L^{55}\sum_u\Theta_{K_{S,u}}$, uniformly over the history. The fresh table is independent of
the query conditional on setup and history. Weighting by $\|\xi_d\|^2$ and averaging over
setup costs at most $L^{55}N2^{-24g_0}$ in expected mismatch weight. No factor for the address
space occurs. In the comparison $U\to W$ we change calls last to first, so each changed call
has an unchanged $U$ prefix and a common $W$ suffix. The total output cost is at most
\begin{equation*}
                  4q_o\sqrt{L^{55}N2^{-24g_0}} .
\end{equation*}

It remains to remove exact guesses from the exceptional set. The next game uses $U$
only on $\mathcal E_{\mathrm{col}}$ and $V$ everywhere else. We write
$P^{(0)}$ for this game and $p^{(0)}$ for its output probability, suppressing the fixed side.
The reverse order matters here. In $W\to P^{(0)}$ each call has the \emph{$W$ prefix},
which consults no unused signing string beyond its image. Thus \eqref{eq:17} applies there.
With identical \textsf{Share} tapes the operations differ only on $\mathcal G$, at total
output cost at most
\begin{equation*}
                  4q_o\sqrt{R_{\mathrm{sign}}2^{-h}} .
\end{equation*}
There is no invocation of \eqref{eq:17} on a prefix that has used the classified collision controls.

\subsection{A chain of coherent oracle comparisons}\label{sec:7.2}

The remaining difference is confined to classified collisions. Our target $Z$
always uses $V$ and has output probability $p_V$. For $j\ge1$ the game $P^{(j)}$
samples $j$ independent uniform response tables as in \eqref{eq:18}, \emph{once for the
whole interaction}. It uses $U$ exactly on addresses in $\mathcal E_{\mathrm{col}}$ where
all $j$ tests pass, and $V$ otherwise. All other interfaces stay fixed. Writing $p^{(j)}$
for the averaged output probability, we first bound the distance at the far end of this chain:
\begin{equation*}
          |p^{(D)}-p_V|\le 4q_o \rho_f^{D/2}. \tag{Q1}\label{eq:Q1}
\end{equation*}
For \eqref{eq:Q1} we start at $V$ and install the filtered calls last to first.
Each comparison has a $V$ prefix and a common filtered suffix. The prefix state
and log are independent of every table. At each fixed address in that state the joint pass
probability is bounded by $\rho_f^D$. This is precisely where we can use the single-call
estimate. The suffix may reuse the tables because, conditional on them, the estimate
allows \emph{any} common continuation.

At the near end, Test 6, $D_{6,b'}$, derives the hashes from the decision tops and the
single filter in every oracle from the decision responses. It draws all other coins
locally and returns the adversary's bit. The simultaneous guarantee in \eqref{eq:18} gives
\begin{equation*}
               g(D_{6,b'})=p^{(0)}-p^{(1)}. \tag{Q2}\label{eq:Q2}
\end{equation*}
Repeating this comparison for every remaining filter would charge a separate
decision gap each time. Instead Test 7, $D_{7,b'}$, reads the signed sum of the
remaining differences by interference. Its output need not be the adversary's bit.

Fix $1\le j<D$. There is one distinguished decision table $B$, together with $j-1$
local uniform tables and one further local uniform table $R$. The oracle uses $U$ only
for classified collisions that pass all these filters, and the reference answer
otherwise. We denote this operation by $F_R$, leaving its dependence on $B$ implicit.
With genuine $B$ only the $j$ local filters matter; with uniform $B$ there are $j+1$.
All local tables except $R$ can be sampled classically. We fix them, the decision input
and the other independent game tapes, but do not condition on an adaptive transcript.
The average below is over $R$.

\paragraph{One forward execution.}
Both arms must share the adversary's computation. We represent the interaction by
common isometries separated by $q_o$ secret ports, with final acceptance projector $\Pi$.
For analysis we purify the initial state and retain orthogonal environment records of
classical transmissions, measurements and discarded data. The logs are part of the state,
so $U,V,F_R$ are fixed controlled operations at each port even
when earlier answers changed the logs. A shorter branch can be padded with identities. The
inter-port maps, including the adversary's own maps, are independent of which operation we
supply. In particular no port gives the adversary an oracle description as classical data.
This representation can also be used for a measured interactive adversary by tracing out its
inaccessible environment at the end.

Write $A_R$ and $A_V$ for the final unit vectors using $F_R$ everywhere or $V$ everywhere. For
position $s$ let $\psi_s$ be the input vector there with the $V$ prefix, and $L_{R,s}$ the
rest of the computation using $F_R$ \emph{after} this port. Let $P_{R,s}$ project onto the
eligible classified collisions passing every filter at this position. It is diagonal in prefix
and address, which both XOR operations leave intact. Thus $F_R-V=(U-V)P_{R,s}$ at this port.
Define
\begin{equation*}
      T_{R,s,X}= L_{R,s} X P_{R,s}\psi_s,\qquad X\in\{U,V\}.
\end{equation*}
Moving the boundary between a $V$ prefix and an $F_R$ suffix by one port at a time gives
the exact vector identity
\begin{equation*}
      A_R-A_V=\sum_{s=1}^{q_o}(T_{R,s,U}-T_{R,s,V}).
\end{equation*}
Put $A_{R,1}=A_R$, $A_{R,0}=A_V$, $\epsilon_U=1$, $\epsilon_V=-1$. Taking the real part
against the \emph{sum} of the endpoint vectors cancels the two mixed terms. Consequently
\begin{equation*}
\begin{aligned}
 \mathbb E_R[\|\Pi A_R\|^2-\|\Pi A_V\|^2]
    &= \sum_{s=1}^{q_o}\sum_{\ell=0}^1\sum_{X\in\{U,V\}}
          \epsilon_X\,m_{s,\ell,X},\\
 m_{s,\ell,X}&=\mathbb E_R\,\mathrm{Re}
                    \langle A_{R,\ell}|\Pi|T_{R,s,X}\rangle .
\end{aligned} \tag{Q3}\label{eq:Q3}
\end{equation*}

\paragraph{Reading one term.}
The two arms differ in when they prepare the table. Delaying preparation in one
arm lets us normalize on passing tables, gaining a factor $1/\alpha$ before mixing.
The challenger holds a private control qubit initially in $|+\rangle$, a table
register initially zero and a success bit. The control acts \emph{only on the
challenger}; both arms run the same adversary.

\begin{enumerate}
\item On control zero the challenger prepares the uniform superposition of $R$ before the first secret port. Success is one. All ports use $F_R$ for $\ell=1$ or $V$ for $\ell=0$.
\item On control one the table register stays at zero through the $V$ prefix. At slot $s$ the success bit is one exactly for a classified collision passing the distinguished test and the $j-1$ fixed local tests. On success the challenger prepares $R$ for this address by the normalized procedure of Section~\ref{sec:6.2}, applies $X$ and uses $F_R$ throughout the suffix. On failure the bit stays zero and any legal circuit completion suffices. The challenger retains the success bit and table but erases all temporary data.
\item The challenger measures the control in the $X$ basis (the Pauli measurement) and reads the success and output bits. On success and acceptance it returns one for $+$ and zero for $-$. In every other case it returns a fresh fair bit.
\end{enumerate}

Before measurement, the two control components, with their common $1/\sqrt2$ omitted
and projected onto success, are exactly
\begin{equation*}
   \frac1{\sqrt{|\mathcal T|}}\sum_R|R\rangle A_{R,\ell},
   \qquad
   \frac1{\alpha\sqrt{|\mathcal T|}}\sum_R |R\rangle T_{R,s,X}. \tag{Q4}\label{eq:Q4}
\end{equation*}
Indeed $\psi_s$ is independent of $R$. The conditional preparation multiplies each address
amplitude by the missing indicator for $R$ with precisely the displayed normalization.
No postselection occurs. The suffix consults that same register even on a repeated
address. Write $P_+$ and $P_-$ for the joint probabilities of success,
acceptance and the indicated control outcome. Orthogonality of distinct table words gives
$P_+-P_-=m_{s,\ell,X}/\alpha$. Returning a fair bit on all other branches gives output
probability $1/2+(P_+-P_-)/2=1/2+m_{s,\ell,X}/(2\alpha)$. This calculation still holds after
averaging any fixed tapes.

The circuit executes each adversary step once. At a query, one multiplexed reversible
operation acts on the actual address and answer under the private control. Between ports
the adversary continues its ordinary interaction. Classical requests can be
measured normally, since the orthogonal records in the calculation trace out exactly the same
coherences. No inverse of an adversary step, control of an unknown adversary unitary,
persistent copy of a query, or second challenge exchange is used.

\paragraph{Packing the terms.}
Complementing the output for $X=V$ supplies the negative sign. Before the interaction
the test assigns each tuple $(j,s,\ell,X)$ probability $2\alpha$, precisely the weight
that cancels the scale of the readout. The unused mass gives a constant decision bit. For
$q_o\le2^{256k\chi}$ the total is
\begin{equation*}
              8(D-1)q_o\alpha\le8L^3\,2^{-256k\chi}\le1 .
\end{equation*}
With $512k\chi-1$ fair bits, one integer per tuple realizes these weights exactly.
For each $j$, \eqref{eq:Q4} realizes the terms of \eqref{eq:Q3}, so the weighted
genuine-minus-uniform gap is the change of its left side. The $V$ probability cancels because its public
tops have the same marginal and it ignores the decision responses. The first probability
changes from $p^{(j)}$ to $p^{(j+1)}$. Summing gives
\begin{equation*}
              g(D_{7,b'})=p^{(1)}-p^{(D)} . \tag{Q5}\label{eq:Q5}
\end{equation*}
No independence of tests on different addresses was used. The $D-1$ further tables require
only local uniform randomness and polynomial reversible work. Only the distinguished table
comes from the decision input. In the other finite range of Section~\ref{sec:1.2} we can
bypass all these comparisons by Section~\ref{sec:8}.

\subsection{Pairing the two reference experiments}\label{sec:7.3}

The reference service no longer needs the selector to answer a secret query. We can
therefore move the selector dependence in \eqref{eq:19} into the constant term by
writing $P'=P_{b'}-S\delta$. The translation bijects the fresh uniform higher coefficients
for every fixed history. In characteristic two the constant is $m_{b'\oplus s_0}$ and
all slots are $P'(\alpha_i)+x'\delta$. We can sample $P'$ directly with that constant.
The authorized auxiliary fields, evaluation data, authentication,
reference answers and public data have no further dependence on the side or on hidden selector
choices. In particular the quotient $H_0$ in an authorized proof is computed deterministically
from the resulting auxiliary and slot values. The only remaining selector uses are disclosures
and the single constant bit in challenges.

Fix a complete branch of the \emph{classical} interface transcript, including the final bit.
There is no transcript of the secret query addresses. Let $\mathcal C$ be the challenged
receivers and $I_u$ the finally disclosed indices at receiver $u$. For $u\in\mathcal C$ change
its polynomial by the following branchwise change of variables, not by conditioning the
setup distribution on this transcript:
\begin{equation*}
                S_u(T)\longmapsto S_u(T)+
                    \prod_{i\in I_u}\frac{T-\alpha_i}{-\alpha_i}. \tag{20}\label{eq:20}
\end{equation*}
The pairing fixes all other selectors and complements the challenge side. The empty product is one. The added
polynomial has degree below $t$, is one at zero and vanishes on every disclosed point, even
for disclosures before the first challenge. The allowed constant domain is preserved. Fix the
other tapes in public order, including the fresh higher coefficients of $P'$ and all master
\textsf{Share} tapes. The induction along this branch compares \emph{subnormalized} joint
adversary states. Classical challenge replies use the same translated constant and all the same bytes,
disclosure replies agree and eligibility is identical. Between these events the two reference
oracles agree as whole controlled operations, including at every address absent from the
classical branch description. The same adversary instrument therefore gives identical
subnormalized states on the next classical outcome. In particular branch probabilities are
equal. Applying \eqref{eq:20} twice gives the original selectors, and their probabilities are
unchanged. Summing the pairing over classical branches proves $\Pr[Z_0=1]=\Pr[Z_1=1]$. No
decision algorithm guesses the final set or records a query address.

\section{Finite accounting and a single decision algorithm}\label{sec:8}

The reference probabilities cancel exactly. The statistical costs incurred on
the way to them do not. To account for these costs in the final decision gap,
we count the keys and calls before forming the mixture of tests.

For receiver $u$ let $|\mathbb F_u|=2^{\lceil\log(c_u+1)\rceil}$ be its selector field order.
Put $S_{\mathrm{all}}=\sum_u c_u|\mathbb F_u|$ and
$S_{\mathrm{off}}=\sum_u c_u(|\mathbb F_u|-1)$. The count $M_K=S_{\mathrm{all}}+2N$
includes each slot index and both auxiliary indices once per receiver.
Section~\ref{sec:3.3} gives $2N_{\mathrm{tab}}+2\bar V\le L^{55}$. Our cost parameters are
\begin{equation*}
\begin{aligned}
 A_0={}&S_{\mathrm{all}}D+N+2N(D+1)g_0+C L^{55}M_K+R_{\mathrm{sign}}\\
      &+4q_o(L^{55}M_K+R_{\mathrm{sign}}+1),\\
 T_0={}&2A_0+1,\qquad \epsilon_0=2^{-D-1}.
\end{aligned} \tag{21}\label{eq:21}
\end{equation*}
The per-side cost of all statistical changes is at most $A_0\epsilon_0$. The first four terms
cover certified tops, prepared roots, removing and installing the authorization projection,
and classical challenge replies. Their units are bounded by $2^{-24g_0}$. The separate
$R_{\mathrm{sign}}$ also covers the extraction estimate below. For the last line of costs use
Section~\ref{sec:7.1} and \eqref{eq:Q1}, with $\sqrt a\le a$ for integer $a\ge1$,
$2^{-12g_0},2^{-h/2},\alpha^D\le\epsilon_0$. These estimates include arrays generated once and
used at many adaptive prefixes.

All tests take one decision input of at most
\begin{equation*}
 \max\{ M_K Dg_0,\ (S_{\mathrm{off}}+2N)m,\ C b_T,\
            8\chi N(21h+2),\ T_0\} \tag{22}\label{eq:22}
\end{equation*}
samples. The five entries cover the two evaluation arrays, switched bases, issued
tags, public hashes with one response table, and the finite comparison. Each test ignores
unused rows, so the bound is a maximum rather than a sum. Only successful
challenges consume decision rows for tags, at most $Cb_T$ rows globally. Preallocating $NC$
labels and their signing tapes uses local coins only. The $NC$ term in $R_{\mathrm{sign}}$
counts potential openings for the statistical estimate, not tag requests. For adaptive
successful challenge ordering, draw the next unused decision rows and keep a fixed independent
secret shift per receiver, as justified in Section~\ref{sec:2}. The local reversible circuits
for a filtered query can scan the polynomially many tables, verify and classify the supplied
address, evaluate the chosen answer and clear their work. A random branch is selected once for
the whole decision algorithm. The runtime and sample bound are polynomial in the security
parameter and interaction resources, with no efficiency claim about their constants.

\paragraph{Accounting for positive intermediate distances.}
The finite comparison of version 1.0.0~\cite{previous} supplies a positive gap on the
same decision law. It outputs one when none of the first $T_0$ rows has zero top and
a response outside the error support. Its signed gap is
\begin{equation*}
 g_* =1-(1-p_*)^{T_0},\qquad p_*=2^{-D}\big(1-(2\eta+1)/Q\big)
      \ge\epsilon_0 .
\end{equation*}
Indeed on the genuine side the predicate always holds, and on the uniform side the rows are
independent. By $(1-p_*)^{-T_0}\ge1+T_0p_*$ we have $2g_*\ge\min(1,T_0\epsilon_0)$. No
distribution is conditioned. If $T_0\epsilon_0>1$ use only this test for \eqref{eq:1}, since
the left side is at most one. This includes $q_o\ge2^D$.

Otherwise define
\begin{equation*}
 L_b=\sum_{i=1}^7 a_i g(D_{i,b}),\qquad
           (a_1,\ldots,a_7)=(1,1,-1,-1,-1,1,1).
\end{equation*}
By the five comparisons of Section~\ref{sec:7}, the two changes in Section~\ref{sec:7.1},
\eqref{eq:Q1}, \eqref{eq:Q2} and \eqref{eq:Q5},
$|p_b-\Pr[Z_b=1]-L_b|\le A_0\epsilon_0$.
The pairing and $2A_0\epsilon_0\le 2g_*$ now give
\begin{equation*}
          \sigma(p_0-p_1)\le \sigma(L_0-L_1)+2g_* . \tag{23}\label{eq:23}
\end{equation*}
Four fair bits select one of sixteen indices. Fourteen correspond to the seven tests
on each side, with the output complemented for a negative coefficient. The last two
select the finite comparison. Sixteen times the signed gap of this mixture is exactly
the right side of \eqref{eq:23}.
This proves \eqref{eq:1}. In particular no query-count factor multiplies a computational
advantage. Every branch uses at most one forward adversary run. On branches requiring none one
can run and discard an independent real interaction if exactly one is desired.

\section{Witness-free simulation, fresh extraction and resources}\label{sec:9}

When the instance has a unique solution, the choice between two valid witnesses
reveals nothing by definition. A different comparison still has content: can we issue
a challenge given only the public instance? The external game checks the submitted
witness and gives the simulator only the successful public request. The
simulator initializes uniform-top genuine slot keys, genuine $K_*$, extraction matrices for
the main check, a uniform share key and share array, and the enabled projection and tree. It
keeps the \emph{retained} oracles and the usual disclosure policy. It issues the tag
in \eqref{eq:16} and uses the authorized witness with zero primary fields and the honest
$r_T$ and carries. A fresh random polynomial with zero constant supplies the same
evaluation to every slot of a row. The simulator never needs the application witness.

We compare the real message with the all-zero embedded vector. The real side follows
Sections~\ref{sec:7} and~\ref{sec:8}. On the simulator side we first make the main
array uniform, then $K_*$ and all unused slots. In both comparisons the known $R_i$
suffice to evaluate the short authorization solution without any switched secret.
The change to \eqref{eq:19} at $b'=1$ follows from \eqref{eq:9}: the retained slots
agree and both assignments are authorized. Restoring the last two groups as in
comparisons 4 and 5 and passing to reference answers gives the other center in Section~\ref{sec:7.3},
with no validity requirement on the zero message. The simulator path has signs $+,+,-,-,+,+$
including \eqref{eq:Q2} and \eqref{eq:Q5} and uses one fewer comparison than the real path.
With a constant at the vacant index in \eqref{eq:23}, the same resources and \eqref{eq:1}
suffice. The simulated setup is private to this experiment. The authorized equations alone
permit a false primary statement. The game, however, passes only externally validated
legal requests to the generator. Issued pairs are excluded from fresh extraction.

\subsection{Extraction after simulated challenges}\label{sec:9.1}

The submitter learns the public verification bit, never the extractor's output.
The adversary may submit polynomially many ciphertexts at arbitrary times or just
one final output. Malformed inputs receive a rejection. A submission is fresh if its
registered pair is absent from the issuance log \emph{at submission time}. For a fresh
accepted pair the extractor decodes the main proof columns with the saved main and slot
secrets and checks the primary equations including $a=1$. It writes the short vector
or failure to a register private to the experiment. The experiment fails if a fresh accepted pair
yields failure or a vector different from the one recovered by an honest quorum.
We make no simulated-share soundness claim under the uniform share-proof key.

Submissions here are classical strings, including strings obtained by a final measurement. All
the intervening decryption and share calls may be coherent. Public verification itself is
freely computable in superposition. For $f=1$, Section~\ref{sec:5.5} forces the primary
equations and correct row decoding under the generated secrets, which are those used by each
honest quorum. Uniqueness among all possible fitting secrets is unnecessary in this game.
Failure therefore implies some fresh verified submission with $f=0$.

Here, unlike at a coherent port, the reduction can stop. The test $D_{\mathrm{col}}$
generates the public hashes from decision tops as in Section~\ref{sec:6.2} but consults
no decision responses while simulating the interaction up to the \emph{first such
classical submission}. If none occurs or the submission gives an exact guess, the test
returns zero. Otherwise it returns \eqref{eq:18} at the classified collision. That collision has the
same law on the two sides. The genuine test always passes and the uniform test passes with
probability $\rho_f\le1/2$. Thus the probability of the collision case is at most
$2g(D_{\mathrm{col}})$. The guess case costs at most $R_{\mathrm{sign}}2^{-h}$ by the stopped
estimate of Section~\ref{sec:6.1}. In this use of \eqref{eq:17} all prior secret ports use
retained answers and never inspect unused strings. The finite comparison covers
$\min(1,R_{\mathrm{sign}}2^{-h})\le2g_*$. Mixing the two tests equally gives
\begin{equation*}
           \Pr[\text{fresh extraction failure}]
                  \le 4\,g(B_{\mathrm{ext}}) . \tag{24}\label{eq:24}
\end{equation*}
Both branches use \eqref{eq:22} and at most one adversary execution. This is a separate
experiment. No extraction cost is added to the privacy coefficient. On real keys the exact
extractor of Section~\ref{sec:5.5} itself can be evaluated reversibly on a superposition with
a clean work register.

\subsection{Ciphertext, share and public-key lengths}\label{sec:9.2}

Column reuse enters the bit count directly. Both proofs use the same $g_0$-bit column
format. The number
of first-message columns is $\bar V+N_F+N_{\mathrm{tab}}$. A mask response uses one residue
and $m$ words of at most $160k+1$ bits. Each table entry uses at most one opening with an
ordinary seed. An upper bound on the proof is
\begin{equation*}
  (\bar V+N_F+N_{\mathrm{tab}})g_0
       +N_F(l+m(160k+1))+N_{\mathrm{tab}}(l+m). \tag{25}\label{eq:25}
\end{equation*}
The counts in Section~\ref{sec:3.3} are exact with zero forms kept, or upper bounds when they
are omitted. Our fixed layout retains every piece. All indices and sizes follow from the
instance and registration. The public challenge follows from the first message. No matrix of
test coefficients, graph description, program, hidden path, or list of points is transmitted.

With $h=8\chi nw$, $b_T=17h+J(1+2h)$ these counts display the full dependence on hash width.
For the ciphertext add $(n+1)w b_T$ tag bits, $4h^2$ label and signature bits, the public
instance and unambiguous formatting. Receiver data are supplied locally. The cubic bound
per cryptographic receiver key includes the roster index. An external name belongs to
public context; if serialized in the key instead, add its encoded length separately.
For a share add its index and row vector. In general
\begin{equation*}
\begin{aligned}
 \bar V &= V+O(k F),\\
 J_c &= O\big((1+\log g_0)(\bar V+\kappa g_0)+R+F+g_0\big),\\
 N_F+N_{\mathrm{tab}} &= O\big(J_c\kappa\, k^4\big).
\end{aligned}
\end{equation*}
The bound $\lambda(4\lambda\kappa)(1+4l\lambda)=O(\kappa k^4)$ per group suffices. For fixed
or polylogarithmic committees $\kappa$ is polylogarithmic, and Section~\ref{sec:5} gives
$V,R,F=\widetilde O(n+r+d)$. Thus \eqref{eq:25} is $\widetilde O(n(n+r+d))$. For $\chi=O(k)$
the tag, label and signature are $\widetilde O(n^2)$. This proves the claimed total size. For
larger committees use \eqref{eq:25} and the layout counts explicitly. The main and share
evaluation arrays together still use $(c|\mathbb F|+2)Dg_0^2$ bits per registration and the
authorization array adds $(D+1)g_0^2$ bits.

For an explicit logarithmic bound, let $\chi=O(k)$, $c=O(1)$ and $r,d=O(n)$. For the squared
norm layout the main check has $V,F=O(nk^2)$ and $R=O(nk)$. In the share check $V,F=O(nk^3)$
and $R=O(nk^2)$. Writing $J_{\mathrm{dist}}$ and $J_{\mathrm{poly}}$ for the two summands of
$J_c$ in Section~\ref{sec:3.3}, the single-column distance groups give
\begin{equation*}
 N_F=\lambda J_{\mathrm{dist}}+4\lambda^2\kappa J_{\mathrm{poly}},
 \qquad N_{\mathrm{tab}}=16l\lambda^3\kappa J_{\mathrm{poly}}
\end{equation*}
when all four forms and both equation families are present. These are also valid upper bounds.
For the main check $J_{\mathrm{dist}}=O(nk^4)$ and $J_{\mathrm{poly}}=O(nk^2)$, giving
$N_F=O(nk^5)$ and $N_{\mathrm{tab}}=O(nk^6)$. Each mask costs $O(nk^2)$ and each table column
$O(nk)$ including the response. Thus the ciphertext takes $O(n^2 k^7+|X|)$ bits. The analogous
share bound is $O(n^2 k^8)$. Here $h=O(nk^2)$ and $b_T=O(nk^4)$, so the widened tag costs
$O(n^2k^5)$ and the label and signature cost $O(n^2k^4)$. \textsf{Share} master tapes and the
private response tables of the reduction contribute zero transmitted bits. The construction
trades computation and large fixed constants for a ciphertext bound. It does not give a
quadratic receiver key or practical parameters.

\subsection{Finite checks}
The 26 deterministic groups in \texttt{verify.py} include a size ledger that varies the
norm, threshold and hash width. The small product example omits a zero polarization
coordinate and so differs from the wire layout. Adaptive replay tests a fixed-tape
identity with correlated coefficients, not the honest sampler. For the coherent
interface the script checks matrix units for two-bit share coins, including disabled
controls, and evaluates a three-port circuit with integer pairs for complex amplitudes.
It retains a classical outcome, checks the two endpoints of \eqref{eq:Q2} separately
and counts identical failures of the widened filters with their exact multiplicities.
These examples do not enumerate the large graphs, prove hardness or establish the
general theorem.

A slot column travels only once. As part of the public proof it enters the
comparison of satisfying assignments. As data read by a server it also enters
the comparison of answer channels. Witness indistinguishability handles the two
proofs of a common row. Where the rows themselves may differ, the reduction
compares filtered answers by interference without recording a query.

\appendix
\section{An explicit integer code for circular errors}\label{sec:A}

This appendix gives the structural fact used by the distance groups. We use the zig-zag graph
method of Reingold, Vadhan and Wigderson~\cite{zigzag}. The proof includes the finite graph
construction so there is no setup success event. The constants are deliberately loose.

\paragraph{Circular distance lemma.}
For a power of two $M\ge 2^{56}g_0$, there is a deterministic polynomial-time constructible
$M$ by $M$ nonnegative integer matrix $A_{\mathrm{c}}$ of row sum 128 with the following
property. For any circumference $\Delta$ here, any $x\in\mathbb Z_\Delta^M$ and $B\ge0$, if
some $|x_i|_\Delta>256^{T_c}B$, then at least $g_0$ pairs $(t,j)$ with $0\le t\le T_c$ have
\begin{equation*}
                     |(A_{\mathrm{c}}^t x)_j|_\Delta>B . \tag{A1}\label{eq:A1}
\end{equation*}
In fact one can count distinct coordinate indices if the time of observation may depend on the
coordinate. The matrix powers have integer row sums $128^t$.

\subsection{A small graph used at each vertex}\label{sec:A.1}

Let $\rho_c=2^{-24}$ and $d_c=2^{192}$. For any even $d'\le d_c$ used below, we need 64 maps
from $d'$ inputs to $d'/2$ outputs, each exactly two-to-one, such that any subset of
$s\le \rho_c d'$ inputs has at least $56s$ distinct neighbors among the maps together.
Multiple incidences count separately when summing, and only distinct outputs count as
neighbors.

For existence take each map by a uniform permutation followed by pairing. Put $\tau=s/d'$ for
$s\ge1$. For a fixed input subset and $56s$ specified outputs the probability that all
incidences land there is at most $(112\tau)^{64s}$ by sampling without replacement within a
map. A union bound over both subsets is at most
\begin{equation*}
 \binom{d'}s\binom{d'/2}{56s}(112\tau)^{64s}
 \ \le\ \left(e^{57}112^8\tau^7\right)^s < 2^{-20s}.
\end{equation*}
Here $e$ is the base of natural logarithms. Summing over positive $s$ gives a bound
below one, so exhaustive enumeration finds a first valid list. Since $d_c$ is an absolute constant, this search
has a fixed finite time bound independent of $n$. For such a subset at most $16s$ of its $64s$
incidences end at an output having another incidence from the subset. Indeed each multiplicity
$u\ge2$ contributes $u\le 2(u-1)$ to this count. Each output has total degree 128 from the
full input.

\subsection{A regular graph of any required power-of-two order}\label{sec:A.2}

For every power of two $N$ construct a symmetric normalized adjacency $P_N$ of degree $d_c$,
allowing loops and multiplicities, with norm at most $\epsilon_c=2^{-32}$ on the orthogonal
complement of constants. We give details of the squaring and zig-zag construction.

For powers of two $N\le d_c^2$ one can even achieve norm $\delta_c=2^{-36}$ with degree either
$d_c$ or $\sqrt{d_c}$. On the binary vector space of that size use a multiset of shifts. On a
nonconstant character the eigenvalue is an average of independent fair signs for uniform
independent shifts. The probability of magnitude above $\delta_c$ is at most
$2\exp(-\sqrt{d_c}\,\delta_c^2/2)$ by the exponential moment bound $\cosh t\le \exp(t^2/2)$.
Even multiplied by $d_c^2$ this is less than one. The characters give an orthogonal basis, so
exhaustive search on these fixed sizes with integer sign tests suffices.

For larger $N$ take the graph already constructed at $N/d_c^2$. Square its walk to give
$d_c^2$ ports per vertex. Pair each two-step path with its reverse, giving an involutive port
permutation $R_0$ on the $N$ new states. At both ends of that permutation we use the
small graph on $d_c^2$ ports of degree $\sqrt{d_c}$. The normalized adjacency is $H R_0 H$
where $H$ applies the small graph within each vertex. It has degree $d_c$ and is symmetric,
with reverse paths again furnishing the port pairing. If $\Pi$ averages within vertices, then
$\|H-\Pi\|\le\delta_c$. On mean-zero states $\Pi R_0\Pi$ has norm at most $\epsilon_c^2$ since
on vertex-constant states it implements the squared walk. Expanding the product gives the
bound $\epsilon_c^2+2\delta_c+\delta_c^2<\epsilon_c$. This proves the claim by induction. All
lists can be built recursively in time polynomial in $N$ with canonical lexicographic
choices and port orders throughout.

\subsection{\texorpdfstring{F\kern.05em rom}{From} edge sets to a matrix}\label{sec:A.3}

When $M\ge d_c$, let $N=M/d_c$. The bipartite graph between two copies of the $N$
vertices has multiplicity matrix $d_c P_N$. Its $M$ edges are distinct \emph{indices},
including parallel copies. At every vertex apply Section~\ref{sec:A.1} to its incident edges
in port order, with $d'=d_c$. Its $d_c/2$ output positions belong only to this vertex. Over
both sides there are $M$ output positions. Order both input and output lists canonically and
identify each with $[M]$. Each output coordinate is the sum of its 128 input incidences. This
defines $A_{\mathrm{c}}$. When $M<d_c$ simply use two vertices with $M$ parallel edges and
apply Section~\ref{sec:A.1} at both with $d'=M$.

For sets $S\subseteq S'\subseteq[M]$ with $0<a=|S|\le g_0$ and $|S'|\le 3a/2$, we claim at
least $3a/2$ output positions have \emph{exactly one incidence from $S'$ and that incidence
comes from $S$}. Call a vertex heavy when more than $\rho_c d'$ of its edges are in $S'$. In
the two-vertex case there are no heavy vertices. In the other case the sets $L_h,R_h$ of heavy
vertices on the two sides each have size at most $|S'|/(\rho_c d_c)$. By applying $P_N$ to the
two indicator vectors after separating their means, the number of edges between them is at
most
\begin{equation*}
 d_c\left(\frac{|L_h||R_h|}{N}+\epsilon_c\sqrt{|L_h||R_h|}\right)
 \le |S'|\left(\frac{|S'|}{\rho_c^2 M}+\frac{\epsilon_c}{\rho_c}\right)
 < |S'|/32 .
\end{equation*}
Thus at least $a-|S'|/32$ edges of $S$ have a light endpoint. Count 64 incidences at one such
endpoint for each. Across all light vertices at most $16\cdot 2|S'|$ incidences from $S'$ are
nonunique by Section~\ref{sec:A.1}. Subtraction leaves at least $64(a-|S'|/32)-32|S'|\ge13a$
unique incidences, each at a distinct output. This proves the claim with slack.

\subsection{Growth despite modular cancellation}\label{sec:A.4}

Cancellation can hide an error at one time without hiding it at every time.
Write $x^{(t)}=A_{\mathrm{c}}^t x$ on the circle. For step $i$ take $\tau_i=256^{T_c-i}B$ and
let $S_i$ consist of indices that at \emph{some} time $0\le t\le i$ have distance greater than
$\tau_i$. Under the hypothesis $S_0$ is nonempty. If $a=|S_i|<g_0$ for $i<T_c$, form $S'$
using the same time interval with threshold $\tau_{i+1}$. It contains $S_i$. If $|S'|\ge3a/2$,
growth already holds for $S_{i+1}$. Otherwise use Section~\ref{sec:A.3} with $S=S_i$. At each
promised output choose a time witnessing its unique input from $S$. At that time all other 127
input incidences have magnitude at most $\tau_{i+1}$. By the reverse triangle inequality on
the circle the output one step later has magnitude greater than
\begin{equation*}
                   \tau_i-127\tau_{i+1}\ \ge\ \tau_{i+1}.
\end{equation*}
This gives $|S_{i+1}|\ge3a/2$. The sets are increasing, and $(3/2)^{T_c}\ge g_0$. Thus
$|S_{T_c}|\ge g_0$, proving \eqref{eq:A1}. The argument needs neither independence nor
randomness of the residuals, and never lifts an arbitrary matrix inverse through a rounding
operation.

\begingroup
\hyphenpenalty=10000
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.
\par\endgroup

\phantomsection

\end{document}